\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in,marginparwidth=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,70,150}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\kb}{\bar k}
\newcommand{\Cinf}{\mathbb C_\infty}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\A}{\mathbb A}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Opt}{\operatorname{Opt}}
\newcommand{\cx}{\operatorname{cx}}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\hh}{\hat h}
\newcommand{\ws}{\mathrm{ws}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathscr D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\widehat{\mathcal M}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\fD}{\mathfrak D}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fm}{\mathfrak m}
\newcommand{\bm}{\mathbf m}
\newcommand{\LD}{\cite{todorov-2026-low-dimension}}
\newcommand{\ld}[1]{\cite[#1]{todorov-2026-low-dimension}}
\newcommand{\doi}[1]{doi:~\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{The Zilber-Pink Conjecture for Curves in Products of Drinfeld Modules}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle
\vspace{0.5em}

\begin{abstract}
We prove the Zilber-Pink conjecture for curves in products of Drinfeld $\mathbb{F}_q[T]$-modules of generic characteristic defined over the algebraic closure of $\mathbb{F}_q(\theta)$. Every irreducible curve in such a product, over an arbitrary algebraically closed field containing it, has only finitely many maximal atypical subvarieties. For curves in powers of the Carlitz module this contains the conjecture of Brownawell and Masser, who proved it for three factors. The proof shows first that the optimal points of the curve have bounded degree, using the Galois representation at infinity, and then that optimal points of bounded degree are finite. We also show that every irreducible subvariety of a normalized product with maximal orders, defined over the algebraic closure of $\mathbb{F}_q(\theta)$, has only finitely many optimal points outside its anomalous locus. The results of this paper are formalized in the Lean~4 proof assistant, assuming previously established results that enter as hypotheses.
\end{abstract}
\vspace{0.8em}

\vspace{1em}

\section{Introduction}\label{sec:intro}

Drinfeld modules are the positive characteristic analogues of the multiplicative group and of elliptic curves, and products of Drinfeld modules play the role of abelian varieties. Many questions of diophantine geometry also carry over to them. Denis formulated the analogues of the Manin-Mumford and Mordell-Lang conjectures \cite{denis-1992-geometrie-diophantienne}, and these were proved for powers of one module by Scanlon \cite{scanlon-2002-torsion-drinfeld} and Ghioca \cite{ghioca-2005-mordell-lang-drinfeld}.

Both conjectures are special cases of the Zilber-Pink conjecture \cite{zilber-2002-exponential-sums,bombieri-masser-zannier-2007-anomalous,habegger-pila-2016-atypical}, which describes how a subvariety meets the special subvarieties of the ambient group. A product of Drinfeld modules is an additive group with an action of the polynomial ring $\Fq[T]$, so it has torsion points, submodules and special subvarieties. If $V$ and $S$ are subvarieties of a group of dimension $n$, their intersection is expected to have dimension $\dim V+\dim S-n$. A component of $V\cap S$ with $S$ special whose dimension is larger than this is an atypical subvariety of $V$, and the conjecture predicts that $V$ has only finitely many maximal atypical subvarieties. For curves in abelian varieties over $\overline{\mathbb Q}$ it was proved by Habegger and Pila \cite{habegger-pila-2016-atypical}. In this paper we prove it for every curve in every product of Drinfeld modules of generic characteristic.

\subsection{The main theorem}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$ and $k=\Fq(\theta)$, and let $\kb$ be the algebraic closure of $k$ in the completion $\Cinf$ of an algebraic closure of $\Fq((1/\theta))$. A Drinfeld $A$-module of rank $r$ with coefficients in $\kb$ is given by $\phi_T(Z)=\theta Z+\kappa_1Z^q+\cdots+\kappa_rZ^{q^r}$ with $\kappa_j\in\kb$ and $\kappa_r\neq0$. It has generic characteristic, because $T$ acts on the tangent space by the transcendental element $\theta$. A product $G=\phi_1\times\cdots\times\phi_n$ of such modules, of arbitrary ranks, is the additive group $\Ga^n$ with the coordinatewise action of $A$. Its special subgroups are defined through its exponential map by Todorov \cite{todorov-2026-weak-zilber-pink}, a special subvariety is a translate of a special subgroup by a torsion point, and for an algebraically closed field $\Omega\supseteq\kb$ every irreducible $V\subseteq G_\Omega$ lies in a smallest special subvariety $\langle V\rangle$. Section~\ref{sec:prelim} recalls these notions. For a special subvariety $Q\supseteq V$, an irreducible $X\subseteq V$ is \emph{atypical} in $Q$ if it is a component of $V\cap S$ for a special subvariety $S$ with $\dim X>\dim V+\dim S-\dim Q$.

\begin{theorem}\label{thm:main}
Let $G$ be a product of Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$, let $\Omega\supseteq\kb$ be an algebraically closed field, and let $C\subseteq G_\Omega$ be an irreducible curve. Then for every special subvariety $Q\supseteq C$, the curve $C$ has only finitely many maximal atypical subvarieties in $Q$.
\end{theorem}

Let $\cC$ be the Carlitz module, $\cC_T(Z)=\theta Z+Z^q$. For $a=(a_1,\ldots,a_n)\in A^n$ and $x\in\Ga^n$ the expressions $\cC_{a_1}(x_1)+\cdots+\cC_{a_n}(x_n)$ are the linear forms on $\cC^n$.

\begin{corollary}\label{cor:bm}
Let $\Omega\supseteq k$ be algebraically closed and $C\subseteq\Ga^n$ an irreducible curve over $\Omega$ on which no nonzero linear form vanishes identically. Then only finitely many points of $C$ are zeros of two linear forms that are linearly independent over $A$.
\end{corollary}

For $q=p$ this is the conjecture of Brownawell and Masser \cite[Section~1]{brownawell-masser-2022-carlitz}, who remark that their arguments extend to arbitrary finite fields. The case $n=2$ is due to Scanlon \cite{scanlon-2002-torsion-drinfeld}. Brownawell and Masser proved the case $n=3$, and for $n\leq4$ it follows from the Zilber-Pink conjecture for products of dimension at most four, proved by Todorov \cite[Corollary~1.2]{todorov-2026-low-dimension}, by the argument in Section~\ref{sec:proof}.

Following Habegger and Pila \cite{habegger-pila-2016-atypical} and Daw and Ren \cite{daw-ren-2018-hyperbolic-ax-schanuel}, an irreducible $W\subseteq V$ is \emph{optimal} in $V$ if every irreducible $W'$ with $W\subsetneq W'\subseteq V$ satisfies $\dim\langle W'\rangle-\dim W'>\dim\langle W\rangle-\dim W$. Every maximal atypical subvariety is optimal \ld{Lemma~4.1}, and the optimal subvarieties of a curve are the curve and its optimal points. So Theorem~\ref{thm:main} is the finiteness of the optimal points of $C$ (Theorem~\ref{thm:curves} for $\Omega=\kb$ and Proposition~\ref{prop:omega} in general).

\subsection{The method}

The reduction of \LD{} moves the problem to a curve $C=C_0\times\{\gamma\}$ in a normalized product $G_J\times G_Q$, where $C_0$ lies in no proper weakly special subvariety of $G_J$ and $\gamma$ lies in no proper special subvariety of $G_Q$ (Section~\ref{sec:reduction}). The proof then has two parts.

The first part shows that the optimal points of $C$ have bounded degree over a field of definition (Theorem~\ref{thm:bd}). We follow the optimal points along an ultrafilter and normalize their heights. The relations of an optimal point $x=(y,\gamma)$ become, in the limit, an identity $A_\infty[y]=u$ in a completed space of normalized heights, where $A_\infty$ is a matrix over the completions at infinity of the endomorphism fields and $u$ comes from the fixed point $\gamma$. The Galois representation at infinity, whose image Zywina determined \cite{zywina-2016-sato-tate-drinfeld}, shows that the entries of $u$ are linearly independent over a skew field of Laurent series in the Frobenius. Across different isogeny classes this uses Zywina's form of the Tate conjecture at infinity \cite[Corollary~4.9]{zywina-2016-sato-tate-drinfeld}. The same identity holds for every Galois conjugate of $x$. A rigidity statement for pairs of points on the difference surface of a quotient curve then shows that conjugates differ by elements of a finite group. Its main input is a positivity property of the normalized degree for the limiting relations (Proposition~\ref{prop:pos}), which we prove for every subvariety from the analytic Ax-Schanuel theorem of \cite{todorov-2026-weak-zilber-pink} and a count of periods. To start the argument we need that optimal points of bounded height are finite, and we prove this with the rigid analytic count of \LD{} applied to the logarithms of the conjugates with the coordinate of $\gamma$ fixed (Proposition~\ref{prop:bh}).

The second part shows that optimal points of bounded degree are finite (Theorem~\ref{thm:bdfin}). Reduced bases of the modules generated by their coordinates separate generators of large and of small normalized height. Large generators give a special subgroup in the special closure of every point, and we project. Small generators lead to an algebraic independence statement for moving generators, which we prove by extending the argument of \ld{Section~9}, an adaptation of the strategy proposed by Coverdale \cite{coverdale-2026-mordell-lang-drinfeld}. Finally, a descent argument passes from $\kb$ to arbitrary $\Omega$ (Proposition~\ref{prop:omega}).

As a by-product, Proposition~\ref{prop:pos} gives the positivity property $\mathrm{Pos}(X,s)$, on which Habegger's bounded height method \cite{habegger-2009-bounded-height} rests, for every irreducible subvariety $X$ over $\kb$ of positive dimension in a normalized product with maximal orders and every $s$ (Corollary~\ref{cor:posall}). This is one of the two inputs that \ld{Section~11} names as missing for the full conjecture. With the counting theorem of \LD{} it gives the finiteness of the optimal points outside the anomalous locus for every irreducible subvariety over $\kb$ of such a product (Corollary~\ref{cor:offan}).

\subsection{Earlier results}

For abelian varieties the strategy of Pila and Zannier \cite{pila-zannier-2008-manin-mumford} in the form of Habegger and Pila \cite{habegger-pila-2016-atypical} combines functional transcendence, point counting, a bounded height theorem \cite{habegger-2009-bounded-height} and lower bounds for Galois orbits. Goel proposed proofs of Manin-Mumford for products of modules of equal rank \cite{goel-2026-manin-mumford-drinfeld} and of a bounded height theorem for curves in arbitrary products \cite{goel-2026-bounded-height-drinfeld}. Brownawell and Masser stated an unlikely intersection conjecture for curves in powers of $\Ga$ with an action of Frobenius and proved it in dimension three \cite{brownawell-masser-2017-additive}, and did the same for powers of the Carlitz module \cite{brownawell-masser-2022-carlitz}. Binyamini, Novikov and Saettone carried out the Pila-Zannier strategy for Manin-Mumford in products of two modules of equal rank \cite{bns-2026-pila-zannier-drinfeld}, with the counting theorem of Binyamini and Kato \cite{binyamini-kato-2025-rigid-pila-wilkie}. Baker showed counterexamples to the Zilber-Pink conjecture in special characteristic and proposed finiteness statements in generic characteristic that are conditional on three hypotheses \cite{baker-2026-unlikely-intersections-drinfeld}. In positive characteristic Kowalski proved a version of Ax's theorem on the intersection of an algebraic subvariety with an analytic subgroup \cite{kowalski-2019-ax-schanuel-arbitrary-char}, and a multiplicative Ax-Schanuel inequality, which he uses to construct green fields \cite{kowalski-2026-green-fields}. Todorov proved the weak Zilber-Pink conjecture for arbitrary products \cite[Theorem~B]{todorov-2026-weak-zilber-pink}, from the Ax-Schanuel theorem of \cite[Theorem~1]{todorov-2026-unified-schanuel}, and the Zilber-Pink conjecture for products of dimension at most four \LD.

\subsection{Organization}

Section~\ref{sec:prelim} recalls notation and the results of \LD{} and \cite{todorov-2026-weak-zilber-pink} that we use. Section~\ref{sec:reduction} reduces Theorem~\ref{thm:main} to curves in normal form. Section~\ref{sec:pos} proves positivity from discrete fibres, Section~\ref{sec:bh} the finiteness of optimal points of bounded height, and Section~\ref{sec:indep} the independence over the skew field. Section~\ref{sec:bd} proves that degrees are bounded and Section~\ref{sec:bdfin} that bounded degree gives finiteness. Section~\ref{sec:proof} proves Theorem~\ref{thm:main} and Corollary~\ref{cor:bm}.

\paragraph{Formal verification.} Theorem~\ref{thm:main}, Corollary~\ref{cor:bm} and Corollaries~\ref{cor:posall} and~\ref{cor:offan} have been formally verified in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}, on top of the formalization of \LD{}. The results that are not available in Lean, among them those of Zywina and of Binyamini and Kato, appear in the formal statements as hypotheses, in the form in which the proofs use them. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-zilber-pink-curves}{GitHub} \cite{drinfeldzilberpinkcurves}, the formalization is registered in the \href{https://palomar-registry.org/entry?id=PALOMAR-2027-01-02-000202&version=1}{Palomar registry}, and it is described in Section~\ref{sec:formal}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation and the results we use}

Let $q=p^w$, $F=\Fq(T)$, identified with $k$ by $T\mapsto\theta$, and $k_\infty=\Fq((1/\theta))$ with $|\theta|=q$. We write $\tau$ for the $q$-th power map and $\tau_0$ for the $p$-th power map. All Drinfeld modules have generic characteristic and coefficients in $\kb$. For a Drinfeld module $\phi$, $e_\phi$ is its exponential and $\Lambda_\phi$ its period lattice. We refer to \LD{} for the notions recalled below, and through it to \cite{todorov-2026-weak-zilber-pink}.

A product $G$, its special subgroups, special and weakly special subvarieties, the special closure $\langle W\rangle$, the smallest special subgroup $J_W$ such that $W$ lies in a coset of $J_W$, and the defect $\delta(W)=\dim\langle W\rangle-\dim W$ are as in \ld{Sections~2.2 and~2.3}. We write $\Opt(V)$ for the set of optimal subvarieties of $V$ and $\Opt_0(V)$ for the set of optimal points. If $W\in\Opt(V)$ and $W\subseteq V'\subseteq V$ with $V'$ irreducible, then $W\in\Opt(V')$. For irreducible $V$ over $\kb$, the set $\Sigma(V)$ of the groups $J_W$ of the weakly optimal $W\subseteq V$ is finite \cite[Theorem~6.4]{todorov-2026-weak-zilber-pink}, and every optimal $W$ has $J_W\in\Sigma(V)$ \ld{Lemma~4.3}.

A \emph{normalized product with maximal orders} is $G'=\prod_\lambda\psi_\lambda^{n_\lambda}$, where the $\psi_\lambda$ are pairwise non-isogenous Drinfeld modules of ranks $r_\lambda$ whose endomorphism fields $E_\lambda$ are separable over $F$ and whose endomorphism rings are the maximal orders $B_\lambda$ \ld{Section~2.4}. Let $E_{\lambda,\infty}$ be the completion of $E_\lambda$ at its unique place above $\infty$, $e_\lambda=[E_\lambda:F]$ and $d_\lambda=r_\lambda/e_\lambda$. A \emph{row} of block $\lambda$ is $b\in B_\lambda^{n_\lambda}$, defining $f_b(y)=\sum_{j\in\lambda}\psi_{\lambda,b_j}(y_j)$, and $\iota$ is the embedding by the linear coefficient, so that $f_b\circ e_{G'}=e_{\psi_\lambda}\circ\iota(b)$. Rows extend to rows over $E_\lambda$ and $E_{\lambda,\infty}$, and $|b|=\max_j|b_j|$. Since $\infty$ has only one place in $E_\lambda$, the absolute value of $\Cinf$ restricts under $\iota$ to that of $E_\lambda$, so $\iota$ extends to an isometric field embedding of $E_{\lambda,\infty}$ into $\Cinf$. In $G'$ the special subgroups are the connected algebraic $A$-submodules. For a point $y$ the rows $b$ with $f_b(y)$ torsion form the \emph{relation module} $R_{y,\lambda}$, and $\codim\langle y\rangle=\sum_\lambda\rk R_{y,\lambda}$ \ld{Lemma~3.1(e)}.

The canonical height is $\hh$, normalized as in \ld{Section~2.5}. For a row $b$ of block $\lambda$ and $y\in G'(\kb)$, the function $\|b\|_y=\hh(f_b(y))^{1/r_\lambda}$ extends to rows over $E_{\lambda,\infty}$, and is homogeneous, $r_\lambda$-subadditive and bounded by $|b|\hh(y)^{1/r_\lambda}$ \ld{Section~5.3}. For an irreducible $X\subseteq G'$ of dimension $d$ and a tuple $\bm$ of $d$ rows, $\Delta_X(\bm)$ is the degree of $f_\bm|_X:X\to\A^d$, zero if it is not dominant, and the normalized degree $\delta_X$ extends continuously to tuples of rows over the $E_{\lambda,\infty}$ \ld{Proposition~5.2}.

We use the following results of \LD{} without restating them: Theorem~2.1 (special subgroups and $E$-rational spaces), Lemma~3.1 (special subgroups of normalized products), Proposition~3.2 (special quotients $f_N:G'\to\prod_\lambda\psi_\lambda^{s_\lambda}$ with $(\ker f_N)^0$ a given special subgroup), Definition~3.4 and Lemma~3.5 (admissible maps preserve $\dim$, $\langle\cdot\rangle$, $J$ and $\delta$), Theorem~3.6 (witness descent), Lemmas~3.7 and~3.8 (reduction to normalized products with maximal orders and to $\langle Y\rangle=G'$), Lemmas~4.1-4.4 and~4.6 (atypical subvarieties are optimal, isolation of optimal points, optimal subvarieties are weakly optimal, optimal points avoid $V^\ws$, projection), the proof of Proposition~4.8 (descent to $\kb$), Section~5.3 and Proposition~5.2 (heights of rows and the normalized degree), Lemmas~5.3, 5.4, 5.5 (approximation of relations, Siu's criterion), Proposition~5.6 (height inequality), Lemma~5.8 and the proofs of Propositions~5.9 and~6.3 (positive definiteness and a lower bound on curves), Section~5.6 (the embedding of $E_{\lambda,\infty}$), Corollary~6.2 (bounded inseparable degree of optimal points), Theorem~6.4 (large Galois orbits), Section~7 (the rigid count), and Sections~9.1-9.4 (representations at infinity, Hasse derivatives, the completed space and algebraic independence). The analytic Ax-Schanuel theorem \cite[Theorem~4.2]{todorov-2026-weak-zilber-pink} is \ld{Theorem~2.3}. We write \emph{Ax-Schanuel} for it.

Theorem~\ref{thm:main} rests on part of the published results listed in \ld{Section~12.1}. It does not use Poonen's lemma, which \LD{} uses only in its Lemma~9.13. The results used are Pink's open image theorem \cite[Theorem~0.2]{pink-1997-mumford-tate} and the Tate conjecture for Drinfeld modules \cite{taguchi-1995-tate,taguchi-1996-phi-modules,tamagawa-1994-tate} through \cite{todorov-2026-weak-zilber-pink,todorov-2026-unified-schanuel}, the open image theorem of Pink and R\"utsche \cite[Theorem~0.2]{pink-rutsche-2009-adelic-openness}, the lower bound of Bosser and Galateau \cite[Theorem~1.8]{bosser-galateau-2019-lower-bounds}, the counting theorem of Binyamini and Kato \cite[Theorem~5.1.3]{binyamini-kato-2025-rigid-pila-wilkie} in the form \ld{Theorem~7.1}, Zywina's open image theorem at infinity \cite[Theorems~1.1 and~1.2 with Lemma~2.2(iii)-(v)]{zywina-2016-sato-tate-drinfeld}, cited here and below with the numbering of arXiv:1110.4098v1, the statement on the centre in \cite[Lemma~2.2(ii)]{zywina-2016-sato-tate-drinfeld}, used only in Lemma~\ref{lem:commutant}, and Cutkosky's volume inequality \cite[Proposition~5.4]{cutkosky-2015-teissier}, used only for one family of surfaces, in Proposition~\ref{prop:rigid}. Products with several isogeny classes use in addition Zywina's statement on the reduced norms of Frobenius elements \cite[Lemma~2.3]{zywina-2016-sato-tate-drinfeld}, through \ld{Lemma~9.3} for coordinates in different blocks, and the consequence \eqref{eq:zywina49} of his form of the Tate conjecture at infinity \cite[Corollary~4.9]{zywina-2016-sato-tate-drinfeld}. Corollary~4.9 rests on Tamagawa's Tate conjecture for restricted modules \cite[Theorem~(2.1)]{tamagawa-1995-tate-semisimplicity}, with details by Stalder \cite[Theorems~4.8 and~5.15]{stalder-2010-semisimplicity} applied at the place $t^{-1}=0$, and on the purity of the $\tau$-modules of Drinfeld modules \cite[Proposition~4.1.1]{anderson-1986-t-motives}.

\subsection{The completed space of normalized heights}\label{ssec:ultra}

Let $K\subseteq\kb$ be a finite extension of $k$. We use the construction of \ld{Section~9.3}. Fix a nonprincipal ultrafilter $\cU$ on $\mathbb N$ and reals $M_i\to\infty$. Let $\cK$ be the ultrapower of $\bar K$, $\fh(a)=\lim_\cU h(a_i)/M_i$ for $a=(a_i)$, $F_b=\{\fh<\infty\}$ and $F_0=\{\fh=0\}$, which is algebraically closed. The completion $\cM$ of $F_b/F_0$ for the distance $\fh(a-b)$ is a left module over $\mathbb L=F_0((\tau_0^{-1}))$. The field $\psi_\lambda(E_{\lambda,\infty})$ acts through the continuous embedding of $E_{\lambda,\infty}$ into $\kb((\tau^{-1}))\subseteq\mathbb L$ that extends $c\mapsto\psi_{\lambda,c}$ \ld{Section~5.6}. It is a ring homomorphism, because it is one on the dense subfield $E_\lambda$. For a sequence $y=(y_i)$ of points of $G'$ with $\hh(y_i)=O(M_i)$ we write $[y]\in\cM^n$, and for a matrix $B$ of rows over the $E_{\lambda,\infty}$ we write $B[y]$ for the action of $\psi(B)$. By the properties of $\|\cdot\|_y$,
\begin{equation}\label{eq:hnorm}
 \fh(b[y])=\lim_\cU\|b\|_{y_i}^{r_\lambda}/M_i
\end{equation}
for every row $b$ of block $\lambda$ over $E_{\lambda,\infty}$. A sequence in a variety $X$ is \emph{$\cU$-generic} in $X$ if every proper closed subset of $X$ contains $\cU$-few of its terms. Every sequence of points of $X$ is $\cU$-generic in a unique irreducible closed subvariety. Let $\cD=\kb((\tau_0^{-1}))\subseteq\mathbb L$.

\section{Reduction to curves in normal form}\label{sec:reduction}

\begin{lemma}\label{lem:pullback}
Let $g:G_1\to G$ be an admissible map and $Y\subseteq G_\Omega$ irreducible. Some irreducible component of $g^{-1}(Y)$ maps onto $Y$, and every irreducible component $Y'$ of $g^{-1}(Y)$ with $g(Y')=Y$ satisfies $\Opt_0(Y)\subseteq g(\Opt_0(Y'))$.
\end{lemma}

\begin{proof}
The components of $g^{-1}(Y)$ have closed images that cover $Y$, so one of them maps onto $Y$. Let $Y'$ be such a component, $x\in\Opt_0(Y)$ and $x'\in Y'$ with $g(x')=x$. If $x'\in W''\subseteq Y'$ with $\dim W''\geq1$ and $\delta(W'')\leq\delta(x')$, then $g(W'')\ni x$ has the same dimension and defect as $W''$ \ld{Lemma~3.5}, against the optimality of $x$.
\end{proof}

\begin{remark}\label{rem:classes}
A nonzero homomorphism between Drinfeld modules of generic characteristic is an isogeny, since it forces the ranks to agree. Let $g:G_1\to G_2$ be an $A$-linear homomorphism of products. If $g$ is finite, every factor of $G_1$ is isogenous to a factor of $G_2$, so $G_1$ has at most as many isogeny classes as $G_2$. If $g$ is surjective, every factor of $G_2$ is isogenous to a factor of $G_1$, so $G_2$ has at most as many isogeny classes as $G_1$. In particular the maps of \ld{Lemmas~3.7 and~3.8}, of \ld{Proposition~3.2} and of Lemma~\ref{lem:normal} below do not increase the number of isogeny classes.
\end{remark}

\begin{definition}\label{def:normal}
A curve $C\subseteq G''=G_J\times G_Q$, with $G_J$ and $G_Q$ normalized products with maximal orders, is \emph{in normal form} if $C=C_0\times\{\gamma\}$, where $J_{C_0}=G_J$ and $\gamma\in G_Q(\kb)$ satisfies $\langle\gamma\rangle=G_Q$. We write $j=\dim G_J$ and $x=(y,\gamma)$ for the points of $C$.
\end{definition}

\begin{lemma}\label{lem:normal}
Let $G'$ be a normalized product with maximal orders and $C\subseteq G'$ an irreducible curve over $\kb$ with $\langle C\rangle=G'$. There are a curve $C_0\times\{\gamma\}$ in normal form in a normalized product $G''$ with maximal orders and a finite surjective $A$-linear homomorphism $g:G''\to G'$ such that $C_0\times\{\gamma\}$ is a component of $g^{-1}(C)$ mapping onto $C$.
\end{lemma}

\begin{proof}
Write $J=J_C=\prod_\lambda e(L_\lambda)$ with $E_\lambda$-rational $L_\lambda$ \ld{Lemma~3.1(a)}, choose $E_\lambda$-rational complements $L'_\lambda$, and let $Q=\prod_\lambda e(L'_\lambda)$. Then $J+Q=G'$ and $J\cap Q$ is finite \ld{Theorem~2.1}. Let $g_J:G_J\to J$ and $g_Q:G_Q\to Q$ be the finite maps of \ld{Lemma~3.8} and $g(a,b)=g_J(a)+g_Q(b)$. It is finite, surjective and $A$-linear between normalized products, hence admissible \ld{Section~3.2}. Fix $c=g(a_0,b_0)\in C$. If $g(a,b)\in C\subseteq c+J$, then $g_J(a-a_0)+g_Q(b-b_0)\in J$, so $g_Q(b-b_0)\in J\cap Q$ and $b$ lies in a finite set. Hence every component of $g^{-1}(C)$ has the form $C_0\times\{\gamma\}$ with $\gamma$ a point, and a component that maps onto $C$ exists and is a curve, because $g$ is finite and surjective. Admissible maps preserve $\langle\cdot\rangle$ and $J$ \ld{Lemma~3.5}, so $\langle C_0\times\{\gamma\}\rangle=G''$ and $J_{C_0\times\{\gamma\}}=G_J\times\{0\}$. The second gives $J_{C_0}=G_J$. If $\gamma$ lay in a proper special $S\subseteq G_Q$, then $C_0\times\{\gamma\}\subseteq G_J\times S$, so $\langle\gamma\rangle=G_Q$.
\end{proof}

\begin{lemma}\label{lem:nfrel}
Let $C=C_0\times\{\gamma\}$ be in normal form in $G''$, $n=\dim G''$, and let $x=(y,\gamma)\in\Opt_0(C)$ with $s=\codim\langle x\rangle$. Then $s\geq2$, and for every block $\lambda$ the map $(b_J,b_Q)\mapsto b_J$ is injective on $R_{x,\lambda}$. In particular $s\leq j$, and $C$ has no optimal points if $j\leq1$. Conversely, every point of $C$ with $\codim\langle x\rangle\geq2$ is optimal.
\end{lemma}

\begin{proof}
If $C\subseteq t+H$ with $t+H$ special, then $G_J\times\{0\}=J_C\subseteq H$, so $H=G_J\times H_Q$ with $\gamma\in t_Q+H_Q$, and $H_Q=G_Q$. So $\langle C\rangle=G''$ and $\delta(C)=n-1$. The only irreducible subvariety of $C$ strictly containing a point is $C$, so a point is optimal if and only if $\delta(x)=n-s<n-1$. If $b_J=0$, then $f_{b_Q}(\gamma)$ is torsion, and $b_Q=0$ because $\langle\gamma\rangle=G_Q$ \ld{Lemma~3.1(e)}.
\end{proof}

\begin{theorem}\label{thm:nf}
Let $C$ be a curve in normal form. Then $\Opt_0(C)$ is finite.
\end{theorem}

Theorem~\ref{thm:nf} is proved in Section~\ref{sec:proof}. We first show how it gives the case $\Omega=\kb$ of Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:curves}
Let $G$ be a product of Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$ and $C\subseteq G$ an irreducible curve over $\kb$. Then $\Opt(C)$ is finite.
\end{theorem}

\begin{proof}[Proof, assuming Theorem~\ref{thm:nf}]
We have $\Opt(C)\subseteq\Opt_0(C)\cup\{C\}$. Let $h:G\to G'$ be the admissible map of \ld{Lemma~3.7} onto a normalized product with maximal orders. By \ld{Theorem~3.6}, $\Opt_0(C)$ lies in the union of $h^{-1}(\Opt_0(h(C)))$ and finitely many points, since the members of $\cY_h(C)$ other than $C$ are points. The map $h$ has finite fibres. By \ld{Lemma~3.8} we may replace $h(C)$ by a curve $C'$ with $\langle C'\rangle=G'$. Lemma~\ref{lem:normal} gives a curve $C_0\times\{\gamma\}$ in normal form that is a component of $g^{-1}(C')$ mapping onto $C'$, and Lemma~\ref{lem:pullback}, applied to this component, gives $\Opt_0(C')\subseteq g(\Opt_0(C_0\times\{\gamma\}))$. Theorem~\ref{thm:nf} concludes. By Remark~\ref{rem:classes}, all products in this argument have at most as many isogeny classes as $G$.
\end{proof}

\section{Positivity from discrete fibres}\label{sec:pos}

\begin{lemma}\label{lem:openmap}
Let $\mathbb K$ be a complete algebraically closed nonarchimedean field with nontrivial absolute value, $\mathbb B^d$ its closed unit polydisc, and $F,F_N:\mathbb B^d\to\mathbb K^d$ analytic maps with $F(0)=F_N(0)=0$, $F^{-1}(0)=\{0\}$ and $\|F_N-F\|\to0$ in the Gauss norm. There is $\varepsilon\in\mathbb K^\times$ with $\varepsilon\mathbb B^d\subseteq F_N(\mathbb B^d)$ for all large $N$.
\end{lemma}

\begin{proof}
By the Nullstellensatz for affinoid algebras \cite{bgr-1984}, the ideal of $\mathbb K\langle z\rangle$ generated by $F_1,\ldots,F_d$ has radical $(z_1,\ldots,z_d)$, so $z_l^M=\sum_ia_{li}F_i$ for some $M$ and $a_{li}\in\mathbb K\langle z\rangle$. Choose $\varepsilon$ with $|\varepsilon|\max\|a_{li}\|<1$. In $\mathbb K\langle z,t\rangle$ let $I_N$ be the ideal generated by the $F_{N,i}(z)-\varepsilon t_i$. Modulo $I_N$ we have $z_l^M\equiv g_l=\sum_ia_{li}(F_i-F_{N,i}+\varepsilon t_i)$, and $\|g_l\|\leq\kappa_0<1$ for large $N$. Dividing by the monic $z_l^M$ with norm control writes every $P$ as $R'+\sum_l(z_l^M-g_l)Q_l+P_1$, with $R'$ of degree less than $M$ in each $z_l$ and $\|P_1\|\leq\kappa_0\|P\|$. Iterating and summing the remainders and the quotients separately, which converge since $\kappa_0<1$, gives $P=R+\sum_l(z_l^M-g_l)Q_l$ with $R$ of degree less than $M$ in each $z_l$. As $z_l^M-g_l\in I_N$, the algebra $B_N=\mathbb K\langle z,t\rangle/I_N$ is generated over $\mathbb K\langle t\rangle$ by the $M^d$ reduced monomials, so it is finite over $\mathbb K\langle t\rangle$. The point $(0,0)$ lies in $\Sp B_N$, and the maximal ideal $\fm$ of $\mathbb K\langle z,t\rangle$ at it has height $2d$. Krull's height theorem in the local ring at $\fm$, for the $d$ generators of $I_N$, gives $\dim\mathbb K\langle z,t\rangle_\fm/I_N\geq2d-d$, so $\dim B_N\geq d$. If the map $\mathbb K\langle t\rangle\to B_N$ had a nonzero kernel $\mathfrak a$, then $B_N$ would be finite over $\mathbb K\langle t\rangle/\mathfrak a$, which has dimension less than $d$ because $\mathbb K\langle t\rangle$ is a domain of dimension $d$. So $\mathbb K\langle t\rangle\to B_N$ is injective and finite, and by lying over every maximal ideal of $\mathbb K\langle t\rangle$, that is every $t\in\mathbb B^d$, has a preimage. So every $t\in\mathbb B^d$ has a preimage $z$ with $F_N(z)=\varepsilon t$.
\end{proof}

\begin{proposition}\label{prop:pos}
Let $G'$ be a normalized product with maximal orders of dimension $n$, $X\subseteq G'$ irreducible over $\kb$ of dimension $d\geq1$, and $b_1,\ldots,b_s$ rows over the $E_{\lambda,\infty}$. Let $U\subseteq X(\Cinf)$ be a nonempty open subset of the smooth locus in the analytic topology with an analytic map $\ell:U\to\Cinf^n$ such that $e_{G'}\circ\ell$ is the identity. If every fibre of $h=(\iota(b_1),\ldots,\iota(b_s))\circ\ell$ on $U$ is discrete, then some $d$ of the rows form a tuple $\bm$ with $\delta_X(\bm)>0$.
\end{proposition}

\begin{proof}
We first find $d$ coordinates of $h$ with an isolated point in a fibre. Choose analytic coordinates on a polydisc in $U$, rescaled to $\mathbb B^d$, and let $H_i\in \mathcal T=\Cinf\langle z_1,\ldots,z_d\rangle$ be the coordinates of $h$ in them. The Tate algebra $\mathcal T$ is noetherian, its maximal ideals are the ideals $\fm_p$ of the points $p\in\mathbb B^d$, and they all have height $d$ \cite{bgr-1984}. For $I\subseteq\{1,\ldots,s\}$ and $p\in\mathbb B^d$ let $J_{I,p}$ be the ideal generated by the $H_i-H_i(p)$ with $i\in I$. Suppose that $P\subseteq\fm_p$ is a prime minimal over $J_{I,p}$ with $|I|\leq\operatorname{ht}P$, as for $I=\emptyset$ and $P=0$. If every $H_l$ is constant on the zero set $V(P)$, then $V(P)$ lies in a fibre of $h$, so it is finite, hence a point, and $P=\fm_p$. Otherwise some $H_l$ is nonconstant on $V(P)$. By the Nullstellensatz \cite{bgr-1984} we may move $p$ in $V(P)$ off the other minimal primes of $J_{I,p}$, which does not change $J_{I,p}$, and we let $P'\subseteq\fm_p$ be a prime minimal over $P+(H_l-H_l(p))$. It strictly contains $P$, so $\operatorname{ht}P'>\operatorname{ht}P\geq|I|$, and it is minimal over $J_{I\cup\{l\},p}$, because $P$ is the only minimal prime of $J_{I,p}$ inside $\fm_p$. Since heights are at most $d$, after finitely many steps $P=\fm_p$, and Krull's height theorem gives $d=\operatorname{ht}\fm_p\leq|I|\leq d$. As $\fm_p$ is a minimal prime of $J_{I,p}$ and the other minimal primes are finitely many closed sets not containing $p$, the point $x_0$ corresponding to $p$ is isolated in its fibre of $h_I$, and $|I|=d$. Let $\bm=(b_i)_{i\in I}$.

Choose analytic coordinates $x(z)$ on a polydisc around $x_0$, rescaled to $\mathbb B^d$, with $x(0)=x_0$. By \ld{Lemma~5.3} there are rows $m_{N,i}$ over the $B_\lambda$ with $|T^Nb_i-m_{N,i}|\leq\rho$. Put $F(z)=\iota(\bm)(\ell(x(z))-\ell(x_0))$ and $F_N(z)=\theta^{-N}\iota(\bm_N)(\ell(x(z))-\ell(x_0))$. After shrinking, $F^{-1}(0)=\{0\}$, and $F_N\to F$ uniformly, so Lemma~\ref{lem:openmap} gives $\varepsilon$. Since $f_b\circ e_{G'}=e_{\psi_\lambda}\circ\iota(b)$,
\[
 f_{\bm_N}(x(z))-f_{\bm_N}(x_0)=\bigl(e_{\psi_{\lambda(i)}}(\theta^NF_{N,i}(z))\bigr)_{i\in I}.
\]
For an $A$-basis $\omega_{\lambda,1},\ldots,\omega_{\lambda,r_\lambda}$ of $\Lambda_{\psi_\lambda}$ there is $C_\lambda$ such that the periods $\sum_la_l\omega_{\lambda,l}$ with $a_l\in A$ of degree at most $N-C_\lambda$ have absolute value at most $|\varepsilon|q^N$. There are at least $c\,q^{Nr_\lambda}$ of them. Let $\xi$ be a point of $\A^d$ close to $f_{\bm_N}(x_0)$ and choose small logarithms $v_i$ of $\xi_i-f_{\bm_N,i}(x_0)$. For every tuple $(\omega_i)$ of such periods, $\theta^{-N}(v_i+\omega_i)_i\in\varepsilon\mathbb B^d$ has a preimage $z$ under $F_N$, and then $f_{\bm_N}(x(z))=\xi$. Distinct tuples give distinct values of $F_N$, hence distinct points $x(z)$. So for all $\xi$ in a nonempty analytic open subset of $\A^d$ the fibre of $f_{\bm_N}|_X$ over $\xi$ has at least $c\,q^{N\sum_{i\in I}r_{\lambda(i)}}$ points. A nonempty analytic open subset is Zariski dense, so $f_{\bm_N}|_X$ is dominant, and over a dense open set its fibres have exactly $[\kb(X):\kb(\A^d)]_\sep\leq\Delta_X(\bm_N)$ points. Hence $\delta_X(\theta^{-N}\bm_N)\geq c$, and $\delta_X(\bm)\geq c$ by continuity \ld{Proposition~5.2}.
\end{proof}

Proposition~\ref{prop:pos} also gives the positivity property of \ld{Section~5.2} for all subvarieties. Let $X\subseteq G'$ be irreducible over $\kb$ of dimension $d$. A \emph{split} of an integer $s$ is a tuple $S=(s_\lambda)$ with $\sum_\lambda s_\lambda=s$ and $0\leq s_\lambda\leq n_\lambda$, and $\Reg_S$ is the set of blockwise matrices $\Psi=(\Psi_\lambda)$, with $\Psi_\lambda$ an $s_\lambda\times n_\lambda$ matrix over the valuation ring of $E_{\lambda,\infty}$ whose reduction has rank $s_\lambda$. For $s\geq d$ let $\delta^{(S)}_X(\Psi)$ be the largest value of $\delta_X$ on $d$ of the rows of $\Psi$. An irreducible $Z$ is \emph{$s$-anomalous} if $Z\subseteq y+H$ for a point $y$ and a special subgroup $H$ with $\dim Z\geq\max(1,s+\dim H-n+1)$, and $X^{\an,s}$ is the union of the $s$-anomalous subvarieties contained in $X$. The variety $X$ satisfies \emph{(i)$_s$} if some special subgroup $H$ has $\dim_p(X\cap(p+H))\geq\max(1,s+\dim H-n+1)$ for every $p\in X$, and \emph{$\mathrm{Pos}(X,s)$} holds if $X$ satisfies (i)$_s$ or $\delta^{(S)}_X>0$ on $\Reg_S$ for every split $S$ of $s$.

\begin{corollary}\label{cor:posall}
Let $G'$ be a normalized product with maximal orders. Then $\mathrm{Pos}(X,s)$ holds for every irreducible $X\subseteq G'$ over $\kb$ of positive dimension and every integer $s$.
\end{corollary}

\begin{proof}
If $s<\dim X$, then (i)$_s$ holds with $H=G'$. Let $s\geq\dim X$ and assume that $X$ fails (i)$_s$. Then $X^{\an,s}$ is a proper closed subset, because $X^{\an,s}$ lies in the finite union of closed sets in the proof of \ld{Lemma~4.5}, and if $X$ lay in one of them it would satisfy (i)$_s$. Let $\Psi\in\Reg_S$ for a split $S$ of $s$. Since $\iota$ is a field embedding of each $E_{\lambda,\infty}$, the matrix $\iota(\Psi)$ has rank $s$. Take a small polydisc $U$ in the smooth locus of $X$ off $X^{\an,s}$ on which $e_{G'}$ has an analytic inverse $\ell$. A positive-dimensional irreducible analytic subset of a fibre of $\iota(\Psi)\circ\ell$ lies in $U$, and its image under $\ell$ lies in an affine space of dimension $n-s$, so it lies in $X^{\an,s}$ by \ld{Lemma~7.4}, against the choice of $U$. So Proposition~\ref{prop:pos} applies, and $\delta^{(S)}_X(\Psi)>0$.
\end{proof}

\begin{corollary}\label{cor:offan}
Let $G'$ be a normalized product with maximal orders and $X\subseteq G'$ irreducible over $\kb$.
\begin{enumerate}
\item[(a)] For every $s$, the points $x\in X(\kb)\setminus X^{\an,s}$ with $\codim\langle x\rangle\geq s$ have bounded canonical height.
\item[(b)] Only finitely many optimal points $x$ of $X$ lie outside $X^{\an,\codim\langle x\rangle}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (a) is \ld{Theorem~5.7} with Corollary~\ref{cor:posall}. For (b) we may assume $1\leq d=\dim X$ and $X\neq G'$, since $G'$ has no optimal points other than itself. If $s<d$, then $X^{\an,s}=X$ by (i)$_s$ with $H=G'$. For each $s$ with $d\leq s\leq n$ and $X^{\an,s}\neq X$, part (a) bounds the heights of the optimal points $x\notin X^{\an,s}$ with $\codim\langle x\rangle\geq s$, and \ld{Theorem~8.1} shows that there are finitely many.
\end{proof}

\section{Optimal points of bounded height}\label{sec:bh}

In this section $C=C_0\times\{\gamma\}$ is in normal form in $G''=G_J\times G_Q$, $K$ is a finite extension of $k$ over which $C$, $\gamma$, the modules and their endomorphisms are defined, and $v$ is a place of $K$ above $\infty$.

\begin{lemma}\label{lem:gammanorm}
There is $c_\gamma>0$ with $\|b\|_\gamma\geq c_\gamma|b|$ for every row $b$ of $G_Q$ over the $E_{\lambda,\infty}$.
\end{lemma}

\begin{proof}
For a nonzero row $b$ over $B_\lambda$ the point $f_b(\gamma)\in\psi_\lambda(K)$ is not torsion, since $\langle\gamma\rangle=G_Q$, so $\hh(f_b(\gamma))\geq\lambda_1>0$ by Northcott's theorem. As in the proof of \ld{Proposition~6.3}, \ld{Lemma~5.8} shows that $\|\cdot\|_\gamma$ is positive definite on $E_{\lambda,\infty}^{n_\lambda}$. It is continuous and homogeneous, so it is bounded below on the unit sphere.
\end{proof}

\begin{lemma}\label{lem:logalg}
Every logarithm of $\gamma$ has coordinates in a finite extension of $K_v$.
\end{lemma}

\begin{proof}
Let $\zeta_l$ be a coordinate of a logarithm, of block $\lambda$. For large $m$ the point $\eta=e_{\psi_\lambda}(\zeta_l/\theta^m)$ is small, and it is a root of $\psi_{\lambda,T^m}(X)=\gamma_l$, hence algebraic over $K$. The logarithm series of $\psi_\lambda$ has coefficients in $K$ and converges at $\eta$ in the complete field $K_v(\eta)$, with value $\zeta_l/\theta^m$.
\end{proof}

\begin{proposition}\label{prop:bh}
For every $h_0$ only finitely many $x\in\Opt_0(C)$ satisfy $\hh(x)\leq h_0$.
\end{proposition}

\begin{proof}
We follow the proof of \ld{Theorem~7.11} and indicate the changes. Fix the periods $\omega_{\lambda,i}$ and bases $\varepsilon_{\lambda,j}$ of $E_\lambda$ in $B_\lambda$ as in \ld{Section~7}, a logarithm $\zeta$ of $\gamma$, and a finite extension $F_v$ of $K_v$ that contains the $\iota(\varepsilon_{\lambda,j})$, the $\omega_{\lambda,i}$ and the coordinates of $\zeta$ (Lemma~\ref{lem:logalg}). Let $x=(y,\gamma)\in\Opt_0(C)$ with $\hh(x)\leq h_0$, $D=[K(x):K]_\sep$, $s=\codim\langle x\rangle$, and $(N,a)$ a pair realizing the complexity $\cx(x)$ of \ld{Section~6}. By \ld{Theorem~6.4}, $\cx(x)\leq c(1+h_0)^\kappa D^\kappa$.

\emph{Charts.} By Lemma~\ref{lem:nfrel} the columns of $N$ belonging to $G_J$ have rank $s_\lambda$ in each block. We choose the pivot minor $N_1$ among these columns, of largest absolute value, and write $\iota(N_1)^{-1}\iota(N)=[I\mid M'\mid P']$, where $I$ and $M'$ occupy the columns of $G_J$ and $P'$ those of $G_Q$. Cramer's rule gives $|M'|\leq1$. Each row $(\beta_J,\beta_Q)$ of $[I\mid M'\mid P']$ lies in $R_{x,\lambda}\otimes E_{\lambda,\infty}$, where $\|\cdot\|_x$ vanishes, so $r_\lambda$-subadditivity gives $\|\beta_Q\|_\gamma^{r_\lambda}\leq\|\beta_J\|_y^{r_\lambda}\leq h_0$. By Lemma~\ref{lem:gammanorm}, $|P'|\leq c_\gamma^{-1}\max(1,h_0)^{1/r_{\min}}$. As in \ld{Lemma~7.2(a)}, the coordinates $M'_{\lambda,j}$ and $P'_{\lambda,j}$ of $M'$ and $P'$ in the bases $\iota(\varepsilon_{\lambda,j})$ lie in $k$, are bounded, and have height at most $c\,\cx(x)^c$. For a point $y$ with coordinates $(M'_{\lambda,j},P'_{\lambda,j},u)$ we write $M'(y)=\sum_j\iota(\varepsilon_{\lambda,j})M'_{\lambda,j}$ and $P'(y)=\sum_j\iota(\varepsilon_{\lambda,j})P'_{\lambda,j}$ blockwise. All conjugates of $x$ have the same $N$, hence the same $M'$ and $P'$.

\emph{Parameters.} For a $K$-embedding $\sigma$ of $K(x)$ into $\Cinf$ through $v$ let $z_\sigma=(z_{\sigma,J},\zeta)$ be the logarithm of $\sigma x=(\sigma y,\gamma)$ with $z_{\sigma,J}$ reduced. As in \ld{Lemma~7.2(b)} there is a unique $u_\sigma\in k^{\sum_\lambda r_\lambda s_\lambda}$ with
\[
 [I\mid M']z_{\sigma,J}+P'\zeta=\Omega_\Lambda u_\sigma,
\]
where $\Omega_\Lambda$ is block diagonal with blocks $(\omega_{\lambda,i})_i$. Its denominators divide a nonzero element of $A$ of size polynomial in $\cx(x)$, and $|u_\sigma|\leq c(1+|P'|)(|z_{\sigma,J}|+|\zeta|)$. By \ld{Lemma~7.3} at least $D/2$ embeddings have $|z_{\sigma,J}|\leq R$ for some $R=R(h_0)$, and for them the parameter point $y_\sigma=(M',P',u_\sigma)$ has height at most $c'D^{c''}$.

\emph{Incidence.} For a chart and a closed polydisc $\Pi$ over $k_\infty$ in the coordinates $(M',P',u)$, with radii in $|k^\times|$, let
\[
 \hat W=\bigl\{(y,z_J)\in\Pi\times B_R^j:\ e_{G_J}(z_J)\in C_0,\ [I\mid M'(y)]z_J+P'(y)\zeta=\Omega_\Lambda u\bigr\},
\]
a Zariski closed subset of a polydisc over $F_v$. We claim that all fibres of $\hat W\to\Pi$ over $\Cinf$-points are finite. A positive-dimensional fibre contains an irreducible analytic curve $Y_1$ with $e_{G_J}(Y_1)\subseteq C_0$ and $Y_1\subseteq a+L_0$, where $L_0=\ker[I\mid M']$ has dimension $j-s$. Let $L_1$ be the smallest $E$-rational subspace with $Y_1\subseteq a+L_1$. Then $e_{G_J}(Y_1)\subseteq C_0\cap(e_{G_J}(a)+H_{L_1})$ \ld{Theorem~2.1}. The set $e_{G_J}(Y_1)$ is infinite, hence Zariski dense in $C_0$, so $G_J=J_{C_0}\subseteq H_{L_1}$ and $\dim L_1=j$. Ax-Schanuel applied to $W=(a+L_0)\times C_0$ gives $j-s+1\geq1+j$, which contradicts $s\geq1$.

\emph{The count.} We run the proof of \ld{Theorem~7.11} with $\cA=\emptyset$ and recall its three steps with the changes.

(1) \emph{Finite presentation.} Since every fibre of $\hat W\to\Pi$ over a $k_\infty$-point is finite, \ld{Theorem~7.6} covers $\Pi(k_\infty)$ by finitely many balls $U$, centred at points of $k^N$, over which $\hat W$ is finite with at most $c_1$ points in each fibre. No Laurent pieces are needed.

(2) \emph{Pieces.} On each ball the image of $\hat W$ is stratified as in \ld{Section~7.5}, and the counting theorem in the form \ld{Theorem~7.1} is applied to each stratum, with base coordinates $(M',P')$, base point $(M'_0,P'_0)\in k^N$ given by $x$, and fibre coordinates $u$. It covers the points $u_\sigma$ of height at most $\mathrm{Ht}=c'D^{c''}$ by at most $C\,\mathrm{Ht}^\varepsilon$ pieces. Each piece has at most $c_0$ elements, or its points lie on analytic sets of some dimension $b\geq1$ inside the stratum whose Zariski closures are among $N_l$ fixed sets $Z_a$.

(3) \emph{Leaves.} Each $Z_a$ carries at most one point $u_\sigma$. This is \ld{Proposition~7.10}, whose proof, with \ld{Lemma~7.9}, uses only the following two facts. First, on $\{(M',P')=(M'_0,P'_0)\}$ the coordinate $z_J$ determines $\Omega_\Lambda u=\ell_0(z_J)+P'_0\zeta$, where $\ell_0(z)=[I\mid M'_0]z$, so $\ell_0$ and $u\mapsto\Omega_\Lambda u$ differ by a translation. Second, \ld{Proposition~7.8} is replaced by the following statement, which uses only $s\geq2$ and so holds for every conjugate.
\begin{quote}
\emph{For an irreducible analytic germ $X$ at $z_{\sigma,J}$ with $e_{G_J}(X)\subseteq C_0$ it is impossible that $\dim X\geq1$ and $\dim\overline{\ell_0(X)}^{\mathrm{Zar}}\leq\dim X$.}
\end{quote}
Indeed, $\dim X=1$, the Zariski closure $\hat Z$ of $X$ has dimension at most $1+(j-s)$, the smallest $E$-rational space containing a translate of $X$ is $\Lie G_J$ as above, and Ax-Schanuel for $\hat Z\times C_0$ gives $2+j-s\geq1+j$, so $s\leq1$. The last step of \ld{Proposition~7.10} uses only the linear independence of the periods over $k_\infty$.

Each $y_\sigma$ comes from at most $c_1$ embeddings, so $D/2\leq C_2D^{c''\varepsilon}$, and $D$ is bounded once $\varepsilon<1/c''$. Then $\cx(x)$ is bounded and only finitely many special closures $\langle x\rangle$ occur. Each $x$ is isolated in $C\cap\langle x\rangle$ \ld{Lemma~4.2}.
\end{proof}

The counting theorem \ld{Theorem~8.1} uses the incidence defined by the full relation $[I\mid M']z=\Omega_\Lambda u$ on $G''$, whose fibres can be positive-dimensional when $\dim J_C\leq n-s$. Fixing the coordinates of the logarithm in $G_Q$ and moving $P'$ into the parameters avoids this, and Lemma~\ref{lem:gammanorm} keeps $P'$ bounded.

\section{Independence over the skew field}\label{sec:indep}

We keep $G'$ a normalized product with maximal orders and $K$ a field of definition as in Section~\ref{sec:bh}. Let $W''$, $Z_\lambda$, $\rho_\lambda$, $\fD_\lambda$, $\Phi_j=\psi_{\lambda(j),T}$ and $D_\sigma=\operatorname{diag}(\rho_j(\sigma))$ be as in \ld{Section~9.1}. Thus $W''$ is the group of elements of $\Gal(K^\sep/K'')$ that act trivially on $\bar\F_q$, for a suitable finite extension $K''$ of $K$, and $\rho_\lambda(\sigma)=\sigma(Z_\lambda)Z_\lambda^{-1}$ for $\sigma\in W''$. The division ring generated by $\rho_\lambda(W'')$ is the centralizer $\fD_\lambda$ of $\psi_\lambda(E_{\lambda,\infty})$ in $\bar K((\tau^{-1}))$, a central division algebra of degree $d_\lambda$ over $\psi_\lambda(E_{\lambda,\infty})$.

\begin{lemma}\label{lem:curveheight}
Let $\Gamma\subseteq G'$ be an irreducible curve over $\kb$ and $(w_i)$ a sequence in $\Gamma$ with $h(w_i)/M_i$ bounded above and below by positive constants. There is $c_\cU>0$ such that $\fh(b[w])=c_\cU\,\delta_\Gamma(b)$ for every row $b$ over the $E_{\lambda,\infty}$. Consequently $\fh(b[w])\geq c\operatorname{dist}(b,N_\Gamma\otimes E_{\lambda,\infty})^{r_\lambda}$, where $N_\Gamma$ is the module of rows of block $\lambda$ that are constant on $\Gamma$.
\end{lemma}

\begin{proof}
Let $\tilde\Gamma$ be the smooth projective model of $\Gamma$, $H$ an ample divisor of degree $e$ on it, and $D_0$ a divisor of degree $0$. For every $N\geq1$ the divisors $ND_0\pm H$ are ample, so the Weil height machine \cite[Chapter~2]{bombieri-gubler-2006-heights} gives $\pm Nh_{D_0}\geq-h_H-O_N(1)$. Hence $h_{D_0}=o(h_H)$, and for a nonconstant rational function $f$ on $\Gamma$ we get $h(f(w))=\deg f\cdot h_H(w)/e+o(h_H(w))$. Along $\cU$, $h_H(w_i)/M_i$ has a positive limit $e\,c_\cU$. For a row $b$ over $B_\lambda$ we have $\deg(f_b|_\Gamma)=\Delta_\Gamma(b)$ and $\hh=h+O_b(1)$, which gives the identity for such rows by \eqref{eq:hnorm}. Both sides are homogeneous, and both are continuous in $b$, by \ld{Proposition~5.2} and by $|\|b\|_w^{r_\lambda}-\|b'\|_w^{r_\lambda}|\leq|b-b'|^{r_\lambda}\hh(w)$. The inequality is the one displayed in the proof of \ld{Proposition~5.9}.
\end{proof}

\begin{lemma}\label{lem:commutant}
Let $R\in\cD$ commute with $\rho_\lambda(\sigma)$ for every $\sigma\in W''$. Then $R\in\psi_\lambda(E_{\lambda,\infty})$.
\end{lemma}

\begin{proof}
Write $\psi$ and $\fD$ for the data of $\lambda$. The elements $\rho_\lambda(\sigma)$ generate $\fD$, so $R$ commutes with $\fD$. In particular $R=\sum_mc_m\tau_0^m$ commutes with the scalars $\Fq\subseteq\fD$, which gives $a^{p^m}=a$ for all $a\in\Fq$ when $c_m\neq0$, so $w$ divides $m$ and $R\in\kb((\tau^{-1}))$. As $R$ commutes with $\psi(E_{\lambda,\infty})\subseteq\fD$, it lies in the centralizer $\fD$ of $\psi(E_{\lambda,\infty})$, and as it commutes with $\fD$, it lies in the centre of $\fD$. This centre is $\psi(E_{\lambda,\infty})$ \cite[Lemma~2.2(ii)]{zywina-2016-sato-tate-drinfeld}.
\end{proof}

\begin{lemma}\label{lem:crossblock}
Let $i$ and $j$ be coordinates in different blocks and $R\in K^\perf((\tau_0^{-1}))$ with $R\rho_j(\sigma)=\rho_i(\sigma)R$ for every $\sigma\in W''$. Then $R=0$.
\end{lemma}

\begin{proof}
Suppose that $R\neq0$. By \ld{Lemma~9.3}, $r_i=r_j$ and $R\Phi_j=\Phi_iR$. Restricting scalars to $\F_p[T]\subseteq A$, the modules $\psi_i=\psi_{\lambda(i)}$ and $\psi_j=\psi_{\lambda(j)}$ become Drinfeld $\F_p[T]$-modules over the finitely generated field $K$, of generic characteristic and rank $wr_i$, written in the Frobenius $\tau_0$. Zywina allows an arbitrary finite constant field. We use his notation with $t=T$ \cite[Section~4.4, Case~1]{zywina-2016-sato-tate-drinfeld}. The $\tau$-module $M_l=K[\tau_0]$ over $K[t]$ has base change $M_l(t)$ to $K(t)$, which is \'etale and pure of weight $1/(wr_i)$ \cite[Proposition~4.1.1]{anderson-1986-t-motives}, and its base change to $K((t^{-1}))$ is $K((\tau_0^{-1}))$, with $t^{-1}$ acting by $m\mapsto m\Phi_l^{-1}$. So $M=M_i(t)\oplus M_j(t)$ is \'etale and pure of weight $1/(wr_i)$.

Over $\bar K((t^{-1}))$, right multiplication $m\mapsto mR$ is linear, because $\Phi_i^{-1}R=R\Phi_j^{-1}$, and it commutes with $\tau_0$. So it is a morphism from the base change of $M_i(t)$ to that of $M_j(t)$, and an off-diagonal element of the endomorphism ring of the base change of $M$. It is invariant under $\Gal(\bar K/K)$, whose fixed field in $\bar K$ is $K^\perf$. Zywina's Corollary~4.9 \cite{zywina-2016-sato-tate-drinfeld} states that if $L$ is finitely generated over $\F_p$, $M$ is \'etale over $L(t)$ and pure of some weight, and $K'$ is a separably closed field containing $L$, then the natural map $\End(M)\otimes_{\F_p(t)}\F_p((t^{-1}))\to\End(K'((t^{-1}))\otimes M)^{\Gal(K'/L)}$ is an isomorphism. Applied with $L=K$ and $K'=\bar K$, it shows that our element lies in $\End(M)\otimes\F_p((t^{-1}))$. The idempotents of the decomposition lie in $\End(M)$, so it lies in $\Hom(M_i(t),M_j(t))\otimes\F_p((t^{-1}))$, which is $0$ by Lemma~\ref{lem:homkt}. So $R=0$.

This argument uses Corollary~4.9 of Zywina only through the following consequence:
\begin{equation}\label{eq:zywina49}
\parbox{0.85\linewidth}{if every $K(t)$-linear map $M_i(t)\to M_j(t)$ that commutes with $\tau_0$ is $0$, then every $R\in K^\perf((\tau_0^{-1}))$ with $\Phi_iR=R\Phi_j$ is $0$.}
\end{equation}
If the product has one isogeny class, the lemma is vacuous.
\end{proof}

The next lemma replaces the passage from $K[t]$ to $K(t)$ that Zywina uses for endomorphisms in \cite[Section~4.4]{zywina-2016-sato-tate-drinfeld}. We keep the notation of the proof above, and we let $\sigma$ act on $K[t]$ and $K(t)$ by $c\mapsto c^p$ on coefficients, so that $\tau_0(gm)=\sigma(g)\tau_0(m)$.

\begin{lemma}\label{lem:homkt}
Let $i$ and $j$ be coordinates in different blocks with $r_i=r_j$. Then every $K(t)$-linear map $f:M_i(t)\to M_j(t)$ that commutes with $\tau_0$ is $0$.
\end{lemma}

\begin{proof}
Let $l\in\{i,j\}$ and $n'=wr_i$. Write $\Phi_l=\theta+\sum_{0<k\leq n'}b_k\tau_0^k$ with $b_{n'}\neq0$. In the basis $e_k=\tau_0^k$, $0\leq k<n'$, of $M_l$ over $K[t]$ we have $\tau_0e_k=e_{k+1}$ for $k<n'-1$ and $\tau_0e_{n'-1}=b_{n'}^{-1}\bigl((t-\theta)e_0-\sum_{0<k<n'}b_ke_k\bigr)$ \cite[Section~4.4, Case~1]{zywina-2016-sato-tate-drinfeld}. So the matrix $T_l$ of $\tau_0$ in this basis has $\det T_l\in K^\times(t-\theta)$, and the $K[t]$-span of $\tau_0(M_l)$ contains $(t-\theta)M_l$.

Suppose that $f\neq0$ and let $L=f(M_i)+M_j\subseteq M_j(t)$. It is a finitely generated torsion free $K[t]$-module containing $M_j$, hence free of rank $n'$, and it is stable under $\tau_0$. The $K[t]$-span of $\tau_0(L)$ is $f(K[t]\tau_0(M_i))+K[t]\tau_0(M_j)$, which contains $(t-\theta)L$. Write a basis of $L$ as $(e_0,\ldots,e_{n'-1})P$ with $P\in\mathrm{GL}_{n'}(K(t))$. Since $M_j\subseteq L$, the matrix $P^{-1}$ has entries in $K[t]$. Put $g=\det P^{-1}\in K[t]\setminus\{0\}$. The matrix of $\tau_0$ on $L$ is $T_L=P^{-1}T_j\sigma(P)$. It has entries in $K[t]$ and $\det T_L=g\det T_j/\sigma(g)$. Since $(t-\theta)K[t]^{n'}\subseteq T_LK[t]^{n'}$, the determinant of $T_L$ divides $(t-\theta)^{n'}$, so $\det T_L\in K^\times(t-\theta)^{e'}$ for some $e'\geq0$. Hence $g\,(t-\theta)\in K^\times(t-\theta)^{e'}\sigma(g)$. As $g$ and $\sigma(g)$ have the same degree, $e'=1$, and the monic polynomial $g_0\in K^\times g$ satisfies $\sigma(g_0)=g_0$. So $g_0\in\F_p[t]$. Here it matters that $\det T_L$ is a power of $t-\theta$, and not only that $\sigma(g)$ divides $(t-\theta)g$. The divisibility alone allows the factor $t-\theta^{1/p}$ when $\theta\in K^p$, but then $\det T_L$ would have the root $\theta^{1/p}$. The adjugate of $P^{-1}$ shows that $gL\subseteq M_j$, hence $g_0L\subseteq M_j$.

So $f_0=g_0f$ maps $M_i$ to $M_j$, is $K[t]$-linear, commutes with $\tau_0$ because $\sigma(g_0)=g_0$, and is nonzero. Being $K$-linear and $\tau_0$-equivariant, it is left $K[\tau_0]$-linear, so $f_0(m)=mu$ with $u=f_0(1)\neq0$. Linearity over $t$ gives $\Phi_iu=f_0(1\cdot t)=u\Phi_j$. So $u$ is a nonzero homomorphism of $\F_p[T]$-modules from $\psi_j$ to $\psi_i$ over $K$. It is $\Fq$-linear \ld{proof of Lemma~9.9}, so it is an isogeny of Drinfeld $A$-modules, which does not exist between different blocks.
\end{proof}

\begin{proposition}\label{prop:indep}
Let $u_1,\ldots,u_m\in\cM$ with $u_l=[x_l]$, where $x_l$ lies in the ultrapower of a finitely generated $A$-module $\Lambda_l\subseteq\psi_{\lambda(l)}(K)$ and $\fh(x_l)<\infty$. If for every block $\lambda$ the $u_l$ with $\lambda(l)=\lambda$ are linearly independent over $E_{\lambda,\infty}$, then $u_1,\ldots,u_m$ are left linearly independent over $\cD$.
\end{proposition}

\begin{proof}
Let $\cR\subseteq\cD^m$ be the left $\cD$-space of the relations $\sum_lR_lu_l=0$, and suppose that $\cR\neq0$. The group $\Gal(\kb/K)$ acts on sequences, preserves $\fh$ and fixes the $u_l$, and its coefficientwise action on $\cD$ is compatible with the action of $\cD$ on $\cM$. So $\cR$ is stable under it, and its reduced echelon basis, which is unique, has coefficients in the fixed field $K^\perf$. Let $R$ be a row of this basis, with pivot $i$, so $R_i=1$, and let $m_0$ be the largest exponent of $\tau_0$ in $R$.

Let $u_{l,N}$ and $s_{l,N}$ be as in \ld{Lemma~9.6} and let $R_{l,N}$ be the truncation of $R_l$ to the exponents at least $-N$. Then $e_N=\sum_lR_{l,N}(u_{l,N})$ satisfies $\fh(e_N)=O(p^{-N})$, because the tails $R_l-R_{l,N}$ have Lipschitz constant $p^{-N}$, the truncations have Lipschitz constant $p^{m_0}$, and $\fh(s_{l,N})=O(q^{-N})$.

Choose $l_N\geq N$ such that $c^{p^{l_N}}\in K$ for the finitely many coefficients $c$ of the $R_{l,N}$. Then $E_N=e_N^{p^{l_N}}$ lies in the ultrapower of $K$, has poles in a finite set of places independent of the index, and lies in the span over the joint constants $C^*$ of \ld{Section~9.2} of the elements $\beta_\nu=c^{p^{l_N}}z_{l,-i}^{p^{m+l_N}}\in K^\sep$, by \ld{Lemma~9.6(ii)}. Here $c$ is the coefficient of $\tau_0^m$ in $R_{l,N}$, with $-N\leq m\leq m_0$, and $i\leq N$, so there are $b_N=O(N^2)$ of them, independently of $l_N$. We may take the $\beta_\nu$ linearly independent over $\bar\F_q$, and write $E_N=\sum_\nu\beta_\nu c_\nu$ with $c_\nu\in C^*$. By \ld{Lemma~9.4(c)} there are derivative orders $a_1,\ldots,a_{b_N}$ with $\det(D^{(a_\mu)}\beta_\nu)\neq0$. Hasse derivatives are $C^*$-linear, the entries $D^{(a)}\beta_\nu$ are diagonal and have $\fh=0$, and $\fh(D^{(a)}E_N)\leq\fh(E_N)$ by \ld{Lemma~9.5(a)}. Cramer's rule and the ultrametric inequality give $\fh(c_\nu)\leq b_N\fh(E_N)$. For $\sigma\in W''$, extended to $\cL=K^\sep C^*$ as $\sigma\otimes1$ \ld{Section~9.2}, we define $\sigma e_N=(\sigma E_N)^{p^{-l_N}}$ and get
\[
 \fh(\sigma e_N)=p^{-l_N}\fh(\sigma E_N)\leq b_N^2\fh(e_N)=O(N^4p^{-N}).
\]
Since $\sigma$ fixes $K^\perf$ and commutes with $p$-th powers, $\sigma e_N=\sum_lR_{l,N}(\sigma u_{l,N})$, which tends to $\sum_lR_l\rho_l(\sigma)u_l$ by \ld{Lemma~9.6(iii)}. So $RD_\sigma\in\cR$. The row $RD_\sigma-\rho_i(\sigma)R\in\cR$ vanishes on all pivot columns, so it is $0$, that is $R_l\rho_l(\sigma)=\rho_i(\sigma)R_l$ for all $l$. By Lemma~\ref{lem:commutant}, $R_l\in\psi(E_{\lambda,\infty})$ for $l$ in the block $\lambda$ of $i$, and by Lemma~\ref{lem:crossblock}, $R_l=0$ for $l$ in other blocks. So $R$ is a nonzero relation over $E_{\lambda,\infty}$ among the $u_l$ of block $\lambda$, a contradiction.
\end{proof}

\section{Bounded degree}\label{sec:bd}

\begin{theorem}\label{thm:bd}
Let $C=C_0\times\{\gamma\}$ be in normal form with $j\geq2$, defined over $K$. There is $D_C$ such that $[K(x):K]\leq D_C$ for every $x\in\Opt_0(C)$.
\end{theorem}

Suppose that Theorem~\ref{thm:bd} fails. Choose $x_i=(y_i,\gamma)\in\Opt_0(C)$ with $[K(x_i):K]\to\infty$. By Proposition~\ref{prop:bh}, $M_i=\hh(x_i)\to\infty$, and we use these $M_i$ in Section~\ref{ssec:ultra}. Passing to a set in $\cU$, we may assume that $s=\codim\langle x_i\rangle$ and its split $(s_\lambda)$ do not depend on $i$. Then $s\geq2$ by Lemma~\ref{lem:nfrel}. Let $\sigma_i\in\Gal(\kb/K)$ be arbitrary and write $\sigma y=(\sigma_iy_i)$. The points $y_i$ are distinct for $\cU$-most $i$, so $(y_i)$ is $\cU$-generic in $C_0$, and $h(y_i)/M_i$ is bounded above and below.

\begin{lemma}\label{lem:limit}
There are a blockwise $s\times j$ matrix $A_\infty$ over the $E_{\lambda,\infty}$ with an identity minor in each block and $u\in\cM^s$ such that $A_\infty[y]=u=A_\infty[\sigma y]$. Each entry of $u$ is $[x_l]$ with $x_l$ in the ultrapower of the $A$-module generated by the points $f_b(\gamma)$ with $b$ in a finite generating set of rows over $B_\lambda$. The entries of $u$ are left linearly independent over $\cD$.
\end{lemma}

\begin{proof}
As in the proof of Proposition~\ref{prop:bh}, choose $s$ relation rows of $x_i$, independent in each block, and normalize them to $[A_i\mid P_i]$ with $|A_i|\leq1$ and an identity minor among the columns of $G_J$. The same argument gives $|P_i|^{r_\lambda}\leq c_\gamma^{-r_\lambda}\hh(y_i)\leq c\,M_i$. By \ld{Lemma~5.3} choose $B_i$ over the $B_\lambda$ with $|P_i-B_i|\leq\rho$. Then the rows of $P_i-B_i$ have $\|\cdot\|_\gamma$ bounded independently of $i$. Let $A_\infty=\lim_\cU A_i$ and $u=-[f_{B_i}(\gamma)]$, whose entries have the stated form and finite $\fh$. For a matrix $A'$ over the $E_\lambda$ with $|A'-A_\infty|\leq\eta$, the $r_\lambda$-subadditivity of $\|\cdot\|_{x_i}$ and its vanishing on relation rows give $\fh(A'[y]-u)\leq\eta^{r_{\min}}+0$ in every coordinate, by \eqref{eq:hnorm}. Letting $\eta\to0$ gives $A_\infty[y]=u$. The relations of $x_i$ are relations of $\sigma_ix_i$, because they are defined over $K$, and $\gamma$ and the heights are invariant under $\sigma_i$, so the same argument gives $A_\infty[\sigma y]=u$.

Let $c$ be a nonzero row of one block over $E_{\lambda,\infty}$ with $c\,u=0$. Then $(cA_\infty)[y]=0$ with $cA_\infty\neq0$. Since $J_{C_0}=G_J$, no nonzero row is constant on $C_0$, and Lemma~\ref{lem:curveheight} gives $\fh((cA_\infty)[y])>0$, a contradiction. So the entries of $u$ of each block are linearly independent over $E_{\lambda,\infty}$, and Proposition~\ref{prop:indep} applies.
\end{proof}

\begin{lemma}\label{lem:quotient}
Let $L$ be the largest special subgroup of $G_J$ with $\Lie L\subseteq\ker\iota(A_\infty)$, let $\pi=f_{N_\pi}:G_J\to J'$ be a special quotient with $(\ker\pi)^0=L$ \ld{Proposition~3.2}, and put $C'=\overline{\pi(C_0)}$ and $z_i=\pi(y_i)$. Then $A_\infty=A'N_\pi$ for a matrix $A'$ of rank $s$, $A'[z]=u=A'[\sigma z]$, and $\ker\iota(A')$ contains no nonzero $E$-rational subspace. Moreover $C'$ is a curve with $J_{C'}=J'$, the variety $D_{C'}=\overline{\{c_1-c_2:c_1,c_2\in C'\}}$ is a surface, and the stabilizer $\mathfrak S=\Stab(C')(\kb)$ of $C'$ under translations is finite.
\end{lemma}

\begin{proof}
Sums of special subgroups are special \ld{Theorem~2.1}, so $L$ exists, and $L\neq G_J$ since $\iota(A_\infty)$ has rank $s\geq2$. The rows of $N_\pi$ form an $E$-basis of the annihilator of $\Lie L$, and the rows of $A_\infty$ lie in its span over the $E_{\lambda,\infty}$, which gives $A'$. Then $A'[z]=A'N_\pi[y]=A_\infty[y]$, and likewise for $\sigma z$. An $E$-rational subspace of $\ker\iota(A')$ would pull back to an $E$-rational subspace of $\ker\iota(A_\infty)$ strictly containing $\Lie L$. If $C'\subseteq c+J''$ with $J''$ special, then $C_0$ lies in a component of $\pi^{-1}(c+J'')$, a coset of $(\pi^{-1}(J''))^0$, so $J'=\pi(G_J)\subseteq J''$. If $C'$ were a point, $C_0$ would lie in a coset of $L$.

Suppose that $C'\subseteq c+L'$ for a one-dimensional connected algebraic subgroup $L'$ of $\Ga^{\dim J'}$, not necessarily special. Then $L'$ is the image of $\Ga$ under $t\mapsto(P_1(t),\ldots,P_{m}(t))$ with additive polynomials $P_l\in\kb[\tau_0]$, so $z_i=c+P(t_i)$ with $h(t_i)\leq h(z_i)+O(1)$, since some $P_l$ is nonconstant, and $[z]=P[t]$ with $P$ a column over $\cD$. Then $u=(A'P)[t]$, and all entries of $u$ lie in one left $\cD$-line, against Lemma~\ref{lem:limit} and $s\geq2$. If $D_{C'}$ were a curve, $C'$ would be a translate of it and $D_{C'}$ a one-dimensional algebraic group, and if $\mathfrak S$ were infinite, $C'$ would be a translate of $\mathfrak S^0$. Both are excluded.
\end{proof}

\begin{lemma}\label{lem:diffpos}
There are two rows $b_1,b_2$ of $A'$ with $\delta_{D_{C'}}(b_1,b_2)>0$.
\end{lemma}

\begin{proof}
We apply Proposition~\ref{prop:pos} to the surface $X=D_{C'}$ in $J'$, a small polydisc $U$ in its smooth locus, and the rows of $A'$. Suppose that a fibre of $\iota(A')\circ\ell$ contains an irreducible analytic germ $Y$ with $\dim Y\geq1$. Let $L_Y$ be the smallest $E$-rational subspace with $\ell(Y)\subseteq a+L_Y$, and $V$ the component of $D_{C'}\cap(e(a)+H_{L_Y})$ containing $e(Y)$. Ax-Schanuel for $W=(a+(L_Y\cap\ker\iota(A')))\times V$ gives
\[
 \dim V\geq\dim Y+\dim L_Y-\dim(L_Y\cap\ker\iota(A'))=\dim Y+\rk\bigl(\iota(A')|_{L_Y}\bigr)\geq2,
\]
since the rank is positive by Lemma~\ref{lem:quotient}. So $V=D_{C'}$. Since $D_{C'}$ contains the translates $C'-c$ for $c\in C'$, it is not contained in a coset of a proper special subgroup of $J'$, so $H_{L_Y}=J'$ and the rank is $s$. Then $\dim V\geq1+s\geq3$, a contradiction. So all fibres are discrete, and Proposition~\ref{prop:pos} gives the two rows.
\end{proof}

\begin{proposition}\label{prop:rigid}
Put $z'_i=\sigma_iz_i$ and $w_i=z'_i-z_i$. Then there is $c\in\mathfrak S$ with $w_i=c$ for $\cU$-most $i$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:quotient}, $A'[w]=0$. Let $B\subseteq C'\times C'$ be the irreducible subvariety in which $(z_i,z'_i)$ is $\cU$-generic. It is not a point, since $h(z_i)\to\infty$, and $\hh(z'_i)=\hh(z_i)$ is comparable to $M_i$ by Lemma~\ref{lem:curveheight} applied to $\pi|_{C_0}$, a nonconstant map of curves. Let $\mu(v,v')=v'-v$.

\emph{Case $B=C'\times C'$.} We work on the surface $X=C'\times C'$ in the normalized product $J'\times J'$. For a row $b$ of $J'$ let $\tilde b=(-b,b)$, so that $f_{\tilde b}=f_b\circ\mu$ on $X$. The map $\mu:X\to D_{C'}$ is dominant and generically finite, so $\Delta_X(\tilde b_1,\tilde b_2)=\deg\mu\cdot\Delta_{D_{C'}}(b_1,b_2)$ for integral rows, and hence $\delta_X(\tilde b_1,\tilde b_2)=\deg\mu\cdot\delta_{D_{C'}}(b_1,b_2)$ for all rows. Let $b_1,b_2$ be the rows of Lemma~\ref{lem:diffpos} and $\delta_0=\delta_X(\tilde b_1,\tilde b_2)>0$. Choose integral rows $m_{N,l}$ with $|m_{N,l}-Q_\lambda b_l|\leq\rho$, where $Q_\lambda\in A$ satisfies $|Q_\lambda|^{r_\lambda}=W_N=q^{NL'}$ for $L'=\operatorname{lcm}_\lambda r_\lambda$ \ld{Lemmas~5.3 and~5.4}. By continuity $\Delta_X(\tilde\bm_N)\geq W_N^2\delta_0/2$ for large $N$, and $w(\tilde m_{N,l})\leq c_1W_N$. So \ld{Proposition~5.6} gives a dense open $U_N\subseteq X$ and $c(\bm_N)$ with
\[
 \sum_{l=1}^2\hh(f_{m_{N,l}}(v'-v))\geq c_2W_N\bigl(\hh(v)+\hh(v')\bigr)-c(\bm_N)\qquad((v,v')\in U_N(\kb)),
\]
where $c_2>0$ does not depend on $N$. For fixed $N$, $\cU$-most pairs $(z_i,z'_i)$ lie in $U_N$, because they are $\cU$-generic in $X$. On the other hand $\|m_{N,l}\|_{w_i}^{r_\lambda}\leq W_N\|b_l\|_{w_i}^{r_\lambda}+\rho^{r_\lambda}\hh(w_i)$, with $\hh(w_i)\leq\hh(z_i)+\hh(z'_i)=2\hh(z_i)$, and $\|b_l\|_{w_i}^{r_\lambda}=o(M_i)$ by \eqref{eq:hnorm} and $A'[w]=0$. Put $\xi=\lim_\cU\hh(z_i)/M_i>0$. Dividing by $M_i$ and passing to the limit gives $2c_2W_N\xi\leq4\max_\lambda\rho^{r_\lambda}\xi$, which fails for large $N$.

\emph{Case $B$ a curve on which $\mu$ is nonconstant.} Then $\Gamma=\overline{\mu(B)}$ is a curve, $(w_i)$ is $\cU$-generic in $\Gamma$, and $h(w_i)/M_i$ is bounded above and below, by the height comparison in the proof of Lemma~\ref{lem:curveheight} applied to the nonconstant functions $\mu$ and $\mathrm{pr}_1$ on the curve $B$. The group $J_\Gamma$ is a nonzero special subgroup and $\Lie J_\Gamma$ is $E$-rational, so some row $b$ of $A'$ does not vanish on it, that is $b\notin N_\Gamma\otimes E_{\lambda,\infty}$. Lemma~\ref{lem:curveheight} gives $\fh(b[w])>0$, against $A'[w]=0$.

\emph{Remaining case.} The map $\mu$ is constant on the curve $B$, so $w_i=c$ for $\cU$-most $i$. The points $z'_i=z_i+c$ lie on $C'$, and there are infinitely many of them, so $C'+c=C'$ and $c\in\mathfrak S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bd}]
For each $i$ choose $\sigma_i$ with $\sigma_iz_i-z_i\notin\mathfrak S$ if such an element exists, and $\sigma_i=1$ otherwise. By Proposition~\ref{prop:rigid}, for $\cU$-most $i$ no such element exists. So the Galois orbit of $z_i$ lies in $z_i+\mathfrak S$ and $[K(z_i):K]_\sep\leq|\mathfrak S|$. The fibres of $\pi|_{C_0}$ are intersections of $C_0$ with finitely many cosets of $L$, none of which contains $C_0$, so by the Bezout inequality \cite{heintz-1983-definability} they have at most $b_\pi$ points, with $b_\pi$ independent of $i$. Hence $[K(x_i):K]_\sep\leq|\mathfrak S|b_\pi$, and \ld{Corollary~6.2} bounds the inseparable degree. This contradicts the choice of the $x_i$.
\end{proof}

\section{Bounded degree gives finiteness}\label{sec:bdfin}

\begin{lemma}\label{lem:reduced}
Let $E$ be a finite extension of $F$ with one place above $\infty$, $B$ the integral closure of $A$ in $E$, and $P$ a lattice of rank $t$ in an $E_\infty$-vector space with an ultrametric norm $p$ given by a basis. There are $C$ and $a_0\in A\setminus\{0\}$, depending only on $B$ and $t$, and an $E_\infty$-basis $w_1,\ldots,w_t$ of elements of $P$ with $a_0P\subseteq\sum_lBw_l$ and $\max_l|c_l|p(w_l)\leq C\,p(\sum_lc_lw_l)$ for all $c_l\in E_\infty$.
\end{lemma}

\begin{proof}
We argue by induction on $t$. The quotient $E_\infty/B$ is compact, and every element of $E_\infty$ has distance at most $\rho$ from $B$. Let $w_1\in P$ be a nonzero element of minimal norm and $I=\{c\in E:cw_1\in P\}$, a fractional ideal containing $B$ whose nonzero elements have $|c|\geq1$. Representatives of $I/B$ in the ball of radius $\rho$ have mutual distance at least $1$, so $\#(I/B)\leq C_B$, and a fixed $a_B\in A\setminus\{0\}$ kills $I/B$. After an isometric change of basis $w_1$ lies on the first coordinate. Let $P'$ be the projection of $P$ to the other coordinates. By compactness there is $M_B$ such that for every $z\in E_\infty$ there are $b,c\in B$ with $0<|b|\leq M_B$ and $|bz-c|<1$. If $v'\in P'\setminus\{0\}$ had $p(v')<M_B^{-1}p(w_1)$, a lift $v\in P$ with first coordinate $zw_1$ would give a nonzero element $bv-cw_1$ of norm less than $p(w_1)$. So $P'$ is a lattice whose nonzero elements have norm at least $M_B^{-1}p(w_1)$. Apply the induction hypothesis to $P'$, choose lifts $w_2,\ldots,w_t$ whose first coordinates have norm at most $\rho p(w_1)$, and control $c_1$ by the first coordinate. The denominator is $a_B$ times that of $P'$.
\end{proof}

\begin{corollary}\label{cor:reduced}
Let $\psi=\psi_\lambda$ have rank $r$ and endomorphism ring $B=B_\lambda$, and let $P$ be a finitely generated $B$-submodule of $\psi(\kb)$ modulo torsion, of rank $t$. There are $C'$ and $a_0\neq0$ in $A$, depending only on $\psi$ and $t$, and elements $w_1,\ldots,w_t\in P$ forming a basis of $P\otimes_BE$ such that $a_0P\subseteq\sum_lBw_l$ and $\max_l|c_l|^r\hh(w_l)\leq C'\hh(\sum_lc_lw_l)$, where $\hh$ is extended to $P\otimes_BE_\infty$ by continuity.
\end{corollary}

\begin{proof}
The function $\|v\|=\hh(v)^{1/r}$ extends to $P\otimes_BE_\infty$. It is homogeneous and $r$-subadditive, and it is positive definite by \ld{Lemma~5.8} and Northcott's theorem over a field of definition of $P$. Choose $v_1,\ldots,v_t$ in its compact unit ball with $|\det(v_1,\ldots,v_t)|$ maximal and put $p(\sum_lc_lv_l)=\max_l|c_l|$. Cramer's rule gives $p\leq1$ on the unit ball, so $p\leq c_\lambda\|\cdot\|$ by homogeneity, with $c_\lambda$ depending only on the value group of $E_{\lambda,\infty}$, and $\|\cdot\|\leq t^{1/r}p$ by subadditivity. Lemma~\ref{lem:reduced} for $p$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:hassevar}
Let $t_0$ and $D^{(\nu)}$ be as in \ld{Section~9.2}, let $S$ be a finite set of places of $K$ containing the poles of $t_0$, and let $D_0,t\geq1$. Let $w_1,\ldots,w_t\in K^\sep$ with $[K(w_1,\ldots,w_t):K]\leq D_0$ and $z\in\cO_{K,S}[w_1,\ldots,w_t]$, and put $h_\nu(z)=h(1:z:D^{(1)}z:\cdots:D^{(\nu)}z)$. Then
\[
 h_\nu(z)\leq c_{D_0}h(z)+O_{\nu,D_0,K,S,t}\Bigl(1+\sum_lh(w_l)\Bigr),
\]
where $c_{D_0}$ depends only on $D_0$, and not on $K$, $S$, $t$ or $\nu$.
\end{lemma}

\begin{proof}
Let $L=K(w_1,\ldots,w_t)$ and $D'=[L:K]$. A primitive element $w=\sum_l\alpha_lw_l$ with $\alpha_l$ in a fixed finite subset of $K$ exists, since the coefficient vectors to avoid lie on at most $\binom{D'}{2}$ proper hyperplanes, and $h(w)\leq\sum_lh(w_l)+O(1)$. Write $z=\sum_{i<D'}b_iw^i$ with $b_i\in K$. Cramer's rule for the Vandermonde system of the conjugates of $z$ gives $\sum_ih(b_i)\leq c_{D_0}h(z)+O(1+\sum_lh(w_l))$. The $b_i$ have poles only in $S$, at poles of the $w_l$ and at zeros of the discriminant of $w$, a set $P_z$ of places of total degree $O(1+\sum_lh(w_l))$. For $b\in K$, at a place outside the set $S_0$ of the proof of \ld{Lemma~9.5} the derivative $D^{(a)}$ raises a pole order by at most $a$ and preserves regularity, and at the places of $S_0$ it raises it by a bounded amount. So $h_\nu(b_i)\leq h(b_i)+\nu\sum_{v\in P_z}\deg v+O_\nu(1)$. Implicit differentiation of the minimal polynomial of $w$ expresses the $D^{(c)}w$ as polynomials in $w$, the inverse of the derivative of the minimal polynomial at $w$, and Hasse derivatives of its coefficients, so $h_\nu(w^i)=O_{\nu,D_0}(1+\sum_lh(w_l))$. By the Leibniz rule and the ultrametric inequality, at every place $v$ the maximum over $\nu'\leq\nu$ of $\log^+|D^{(\nu')}z|_v$ is at most $\max_{i,a}\log^+|D^{(a)}b_i|_v+\max_{i,c}\log^+|D^{(c)}w^i|_v$. Summing over $v$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:moving}
Let $D_0,t\geq1$, and let $S$ be a finite set of places of $K$ containing the poles of the coefficients of the $\Phi_j$. For every $n$ let $w_{1,n},\ldots,w_{t,n}\in K^\sep$ generate an extension of degree at most $D_0$, with $h(w_{l,n})=o(M_n)$, and let $\cR_n=\cO_{K,S}[w_{1,n},\ldots,w_{t,n}]$. For $k\geq1$ let $B(k)$ be the sum over $j$ of a bound $E_{j,k}$ for $|h(\Phi_j^k(y))-q^{r_jk}h(y)|$ on $\kb$, of the heights of the coefficients of $\Phi_j^k$, and of the numbers $q^{r_jk}h(b_{j,-a}^{q^a})$ for $a\leq k$, where the $b_{j,-a}$ are the coefficients of $Z_{\lambda(j)}^{-1}$. Let $\kappa_n$ be the largest $k\leq n$ with $k\sum_{i\leq k}B(i)\leq M_n$, or $1$ if there is none, so that $\kappa_n\to\infty$. Let $x=(x_1,\ldots,x_g)\in\cK^g$ with $x_{j,n}\in\cR_n$ of the form $x_{j,n}=\Phi_j^{k_n}(y_{j,n})+r_{j,n}$, where $y_{j,n},r_{j,n}\in\cR_n$, $h(r_{j,n})=o(M_n)$, $q^{r_jk_n}h(y_{j,n})=O(M_n)$, and $k_n\to\infty$ with $k_n\leq\kappa_n$. Suppose that for every block the classes $[x_j]$ are linearly independent over $E_\lambda$. Then $\sum_\alpha a_\alpha x^\alpha\neq0$ for every nonzero finite tuple $(a_\alpha)$ of elements of $\cK$ with $a_{\alpha,n}\in\cR_n$ and $\fh(a_\alpha)=0$.
\end{proposition}

\begin{proof}
The proof of \ld{Proposition~9.10} with Lemmas~9.6 to~9.9 of \LD{} applies with two changes. For two coordinates of the same block the conclusion of \ld{Lemma~9.3} used there needs only the open image. Indeed, $R$ commutes with $\rho_\lambda(W'')$, hence with the division ring $\fD_\lambda$ that it generates \ld{Section~9.1}, which contains $\Phi_\lambda=\psi_{\lambda,T}$. So Zywina's Lemma~2.3 enters only for coordinates in different blocks. First, in \ld{Lemma~9.6} the representative $b_{j,n}$ of a class of $\Lambda_j/\Phi_j^{k_n}\Lambda_j$ is replaced by $r_{j,n}$. With $Y_j=(y_{j,n}^{q^{r_jk_n}})$ and $u_{j,N}$, $s_{j,N}=x_j-u_{j,N}$ defined from $Y_j$ and the coefficients of $Z_{\lambda(j)}^{\pm1}$ as there, statement (i) becomes
\[
 u_{j,N},s_{j,N}\in\textstyle\prod_n\cR_n/\cU,\qquad\fh(s_{j,N})\leq\fh(Y_j)q^{-N}/(q-1),
\]
because $\fh(r_j)=0$ and the costs of that proof are at most $\sum_{i\leq k_n}B(i)\leq M_n/k_n=o(M_n)$. Statements (ii) and (iii) are unchanged, since their proofs use only the $p$-power structure of $Y_j=(y_{j,n}^{q^{r_jk_n}})$ and the coefficients of $Z_\lambda$ and $Z_\lambda^{-1}$. Second, in \ld{Lemma~9.7} the bounds $\fh(D^{(\nu)}s_{j,N})\leq\fh(s_{j,N})$ and $\fh(D^{(\nu)}a_\alpha)=0$ are replaced by $\fh(D^{(\nu)}s_{j,N})\leq c_{D_0}\fh(s_{j,N})$ and $\fh(D^{(\nu)}a_\alpha)=0$, which follow from Lemma~\ref{lem:hassevar}. Indeed, after adjoining to $K$ the coefficients of the $\Phi_j$, the coefficients of $Z_\lambda^{\pm1}$ up to order $N$ and the elements $\beta_l$ of that proof, a finite set for fixed $N$, and enlarging $S$, which does not increase the degrees $[K(w_{1,n},\ldots,w_{t,n}):K]$, so that $c_{D_0}$ is unchanged, the elements $s_{j,N}$, the monomials in $s_N$ and $a$, and their products with the $\beta_l$ lie in the rings $\cR_n$. The constant $c_{D_0}$ does not depend on $\nu$, and for fixed $N$ only finitely many derivative orders occur, so the error term disappears in the ultralimit. So \ld{Lemma~9.7} becomes the following statement. \emph{There is $B'$, independent of $N$ and $\sigma$, such that every echelon coordinate $e$ of $\sigma I_N$ satisfies}
\[
 \fh(e)\leq c_{D_0}B'(N+1)^{3d'}q^{-N}.
\] Lemma~9.4 of \LD{} and the extension $\sigma\otimes1$ concern the ultrapower of $K^\sep$ and the field $\cL$ and hold unchanged. Lemmas~9.8 and~9.9 and the proof of Proposition~9.10 of \LD{} do not use that the modules are finitely generated.
\end{proof}

\begin{theorem}\label{thm:bdfin}
Let $G'$ be a normalized product with maximal orders, $K$ a finite extension of $k$ over which the modules of $G'$ and their endomorphisms are defined, $C\subseteq G'$ an irreducible curve over $K$ and $D_0\geq1$. Only finitely many $x\in\Opt_0(C)$ satisfy $[K(x):K]\leq D_0$.
\end{theorem}

\begin{proof}
We argue by induction on $\dim G'$. Replacing $K$ by $K^{p^{-e}}$ with $p^e\geq D_0$, which is again a global function field, we may assume that all extensions $K(x)/K$ in question are separable. Suppose that there are infinitely many such points $x_n$. They are $\cU$-generic in $C$, and $M_n=\max_{\lambda,i}h(x_{\lambda,i,n})\to\infty$ by Northcott's theorem. For each block let $P_{\lambda,n}$ be the $B_\lambda$-module generated by the coordinates of $x_n$ of block $\lambda$ modulo torsion. Passing to a set in $\cU$, its rank $t_\lambda$ is constant. Corollary~\ref{cor:reduced} gives $w_{\lambda,l,n}\in P_{\lambda,n}$ with
\[
 [x_{\lambda,i,n}]=\sum_lc_{\lambda,il,n}[w_{\lambda,l,n}],\qquad c_{\lambda,il,n}\in a_0^{-1}B_\lambda,\qquad|c_{\lambda,il,n}|^{r_\lambda}\hh(w_{\lambda,l,n})\leq C'M_n.
\]
Each $w_{\lambda,l,n}$ has a nonzero coefficient in some coordinate, and nonzero elements of $a_0^{-1}B_\lambda$ have absolute value at least $|a_0|^{-1}$, so $\hh(w_{\lambda,l,n})=O(M_n)$. The $w_{\lambda,l,n}$ lie in $K(x_n)$.

\emph{A large generator.} Suppose that $\hh(w_{\lambda,l,n})/M_n$ has a positive limit for some $\lambda,l$. Then the coefficient columns $(c_{\lambda,il,n})_i$ of such generators are bounded, hence constant for $\cU$-most $n$. Let $H\neq0$ be the special subgroup whose Lie algebra is spanned by these columns. A relation row of $x_n$ kills every column, because the $w_{\lambda,l,n}$ form an $E_\lambda$-basis of $P_{\lambda,n}\otimes_{B_\lambda}E_\lambda$, so $H\subseteq H_{x_n}$ by \ld{Lemma~3.1(e)}. Let $f=f_N:G'\to G_H=\prod_\lambda\psi_\lambda^{s_\lambda}$ be the special quotient of \ld{Proposition~3.2} with $(\ker f)^0=H$. It is a normalized product with maximal orders whose modules are among the $\psi_\lambda$, and by Remark~\ref{rem:classes} it has at most as many isogeny classes as $G'$. We enlarge $K$ so that $f$ and the curve $C_1$ below are defined over $K$, which does not increase the degrees $[K(x_n):K]$. The point $x_n$ is isolated in $C\cap(x_n+H)\subseteq C\cap\langle x_n\rangle$, so $C_1=\overline{f(C)}$ is a curve and $f|_C$ has finite fibres. We have $\langle f(x_n)\rangle=f(\langle x_n\rangle)$, of dimension $\dim\langle x_n\rangle-\dim H$. If $f(x_n)$ were not optimal in $C_1$, then $\delta(C_1)\leq\delta(f(x_n))$, and since $\langle C\rangle$ lies in a component of $f^{-1}(\langle C_1\rangle)$ \ld{Lemma~3.1(d)} we would get $\delta(C)\leq\delta(C_1)+\dim H\leq\delta(x_n)$, against optimality. So $f(x_n)\in\Opt_0(C_1)$ with $[K(f(x_n)):K]\leq D_0$, and the induction hypothesis leaves finitely many $f(x_n)$, a contradiction.

\emph{All generators small.} Now $\hh(w_{\lambda,l,n})=o(M_n)$ for all $\lambda,l$. Choose $a\in A\setminus\{0\}$ with $aa_0^{-1}B_\lambda\subseteq B_\lambda$. Then $\psi_{\lambda,a}(x_{\lambda,i,n})=\sum_l\psi_{\lambda,b_{il}}(w_{\lambda,l,n})+\tau_{\lambda,i,n}$ with $b_{il}\in B_\lambda$ and torsion points $\tau_{\lambda,i,n}$ of bounded degree, which form a finite set. Fix a basis $\beta_{\lambda,1},\ldots,\beta_{\lambda,e_\lambda}$ of $E_\lambda$ over $F$ in $B_\lambda$. The lattice $\bigoplus_jA\beta_{\lambda,j}$ has finite index in $B_\lambda$. Multiplying $a$ by a nonzero element of $A$ that kills the finitely many torsion points and by one that maps $B_\lambda$ into this lattice, we may assume that $\tau_{\lambda,i,n}=0$ and $b_{il}\in\bigoplus_jA\beta_{\lambda,j}$. Dividing the coordinates of $b_{il}$ in $A$ by $T^{k_n}$ gives $b_{il}=T^{k_n}b'_{il}+d_{il}$ with $b'_{il},d_{il}\in\bigoplus_jA\beta_{\lambda,j}$ and $|d_{il}|\leq Cq^{k_n}$, where $k_n\to\infty$ so slowly that $q^{r_\lambda k_n}\max_l\hh(w_{\lambda,l,n})=o(M_n)$ and the conditions of Proposition~\ref{prop:moving} hold. Then $z_n=\Phi_a(x_n)$ has coordinates $\Phi^{k_n}(u)+r$ with $u=\sum_l\psi_{\lambda,b'_{il}}(w_{\lambda,l,n})$ and $r=\sum_l\psi_{\lambda,d_{il}}(w_{\lambda,l,n})$. Let $S$ contain the poles of the coefficients of the $\psi_{\lambda,T}$ and of the $\psi_{\lambda,\beta_{\lambda,j}}$. Since $b'_{il}$ and $d_{il}$ are $A$-linear combinations of the $\beta_{\lambda,j}$, the elements $u$ and $r$ lie in $\cR_n=\cO_{K,S}[w_{\cdot,n}]$, and $h(r)=o(M_n)$, $q^{r_\lambda k_n}\hh(u)=O(M_n)$. For each block choose $U^{(\lambda)}\in M_{n_\lambda}(B_\lambda)$, invertible over $E_\lambda$, whose first $k_\lambda$ rows span the $E_\lambda$-relations among the classes $[z_{\lambda,i}]$, and write $U(z)=(s,y)$. Then $\fh(s)=0$, the classes $[y]$ are blockwise independent, the coordinates of $y$ have the same form as those of $z$, and $\ell=\sum_\lambda(n_\lambda-k_\lambda)\geq1$, because some coordinate of $x$ has $\fh=1$. The closure $C^\sharp$ of $U\Phi_a(C)$ is a curve over $K$ containing the points $(s_n,y_n)$. We enlarge $S$ by the poles of the coefficients of the $\psi_{\lambda,c}$ for the entries $c$ of the $U^{(\lambda)}$ and of the coefficients of the finitely many polynomial relations over $K$ used below, so that the coordinates of $(s_n,y_n)$ and the elements $a_\alpha$ below lie in $\cR_n$. If $\ell\geq2$, two coordinates of $y$ satisfy a nonzero polynomial over $K$ on $C^\sharp$, against Proposition~\ref{prop:moving}. If $\ell=1$, every coordinate $s_m$ of $s$ satisfies a nonzero polynomial relation $P(s_m,y_1)=\sum_\alpha P_\alpha(s_m)y_1^\alpha=0$ over $K$ on $C^\sharp$. Proposition~\ref{prop:moving} with $a_\alpha=P_\alpha(s_m)$ shows that $P_\alpha(s_m)=0$ for all $\alpha$, so $s_m$ is algebraic over $K$ and, by \L{}o\'s's theorem, constant for $\cU$-most $n$. So infinitely many points of $C^\sharp$ lie on a line $\{s^0\}\times\psi_{\lambda_0}$, and $C^\sharp$ is this line. Then $C$ is a component of the preimage of a translate of a one-dimensional special subgroup under the finite $A$-linear map $U\Phi_a$, hence a translate $x_n+J'$ of a one-dimensional special subgroup \ld{Lemma~3.1(b)}. This contradicts \ld{Lemma~4.4}.
\end{proof}

\section{Proof of the main results}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:nf}]
By Lemma~\ref{lem:nfrel} we may assume $j\geq2$. Theorem~\ref{thm:bd} bounds the degree of the optimal points by $D_C$, and Theorem~\ref{thm:bdfin} for the curve $C$ in the normalized product $G''$ shows that there are finitely many.
\end{proof}

This completes the proof of Theorem~\ref{thm:curves}. The passage to arbitrary $\Omega$ follows the proof of \ld{Proposition~4.8} and adds a projection.

\begin{proposition}\label{prop:omega}
Let $G$ be a product, $\Omega\supseteq\kb$ algebraically closed and $C\subseteq G_\Omega$ an irreducible curve. Then $\Opt(C)$ is finite.
\end{proposition}

\begin{proof}
Let $X$ be the smallest closed subvariety over $\kb$ with $C\subseteq X_\Omega$. It is irreducible and $\langle X\rangle=\langle C\rangle$. Let $e=\dim X-1$. If $e=0$, then $C=X_\Omega$, every optimal point of $C$ is an isolated point of $X_\Omega\cap\langle x\rangle$ \ld{Lemma~4.2}, so it lies in $X(\kb)$ and is optimal in $X$, and Theorem~\ref{thm:curves} applies. Let $e\geq1$. As in the proof of \ld{Proposition~4.8} choose a field $K_0\subseteq\Omega$ finitely generated over $\kb$ over which $C$ is defined by a geometrically irreducible $C_{K_0}$, an irreducible variety $S$ over $\kb$ of dimension $s_0$ with function field $K_0$, the closure $\cX\subseteq G\times S$ of $C_{K_0}$ and the projection $f:\cX\to X$. It is dominant with generic fibre dimension $s_0-e$. The set $\cX^\circ$ of points $p$ with $\dim_pf^{-1}(f(p))\leq s_0-e$ is open \cite[(13.1.3)]{grothendieck-1966-ega-iv-3} and contains the generic point, so $E_\eta=(\cX\setminus\cX^\circ)\cap C_{K_0}$ is finite.

Let $x\in\Opt_0(C)$ not over $E_\eta$, and $Z$ the smallest closed subvariety over $\kb$ containing $x$. The point $x$ is algebraic over $K_0$ \ld{Lemma~4.2}. Let $\xi\in C_{K_0}$ be the corresponding point and $\overline{\{\xi\}}\subseteq\cX$ its closure, of dimension $s_0$, which maps onto $Z$. So $\dim_\xi f^{-1}(f(\xi))\geq s_0-\dim Z$, and $\xi\in\cX^\circ$ gives $\dim Z\geq e$. Since special subvarieties are defined over $\kb$, $\langle Z\rangle=\langle x\rangle$, so $\delta(Z)\leq\delta(x)-e$. Let $M\supseteq Z$ be maximal among the irreducible subvarieties of $X$ with $\delta(M)\leq\delta(Z)$. Then $M\in\Opt(X)$ and $\delta(M)\leq\delta(x)-e<\delta(C)-e=\delta(X)$, so $M\neq X$. As $\dim M\geq e=\dim X-1$, the subvariety $M$ is a divisor of $X$. Its group $J_M$ lies in the finite set $\Sigma(X)$. Fix $J\in\Sigma(X)$ and consider the $M$ with $J_M=J$. Let $f_J:G\to G_J$, the dense open set $U\subseteq Y_1=\overline{f_J(X)}$ and $X_0=X\cap f_J^{-1}(U)$ be as in \ld{Lemma~4.6}, so that $X_0\to U$ is flat of relative dimension $\varrho=\dim X-\dim Y_1$. If $M\not\subseteq X\setminus X_0$, then $M$ meets $X_0$, and the proof of \ld{Lemma~4.6} shows that $f_J(M)$ is a point $z\in U\cap\Opt_0(Y_1)$, that $M$ is a component of $X\cap f_J^{-1}(z)$ and that $\dim M=\varrho$. Then $\dim M=\dim X-1$ shows that $Y_1$ is a curve over $\kb$. The product $G_J$ has at most as many isogeny classes as $G$ (Remark~\ref{rem:classes}), and $\Opt_0(Y_1)$ is finite by Theorem~\ref{thm:curves}, so only finitely many $M$ occur. In all cases $x$ lies in $C\cap Z'_\Omega$ for one of finitely many proper closed subvarieties $Z'\subsetneq X$ over $\kb$. By the minimality of $X$, each $C\cap Z'_\Omega$ is finite. So $\Opt_0(C)$ is finite, and $\Opt(C)\subseteq\Opt_0(C)\cup\{C\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:omega}, $\Opt(C)$ is finite, and \ld{Lemma~4.1} gives the finiteness of the maximal atypical subvarieties of $C$ in every special subvariety $Q\supseteq C$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bm}]
Fix an embedding of $\kb$ into $\Omega$ over $k$. The endomorphism field of $\cC$ has degree dividing the rank $1$ over $k$, so it is $k$, and its endomorphism ring is $A$, because $A$ is integrally closed. So $\cC^n$ is a normalized product with maximal order $A$, and its linear forms are the $f_b$ for rows $b\in A^n$. If $C\subseteq t+H$ with $t+H$ special and proper, choose a nonzero row $b$ with $f_b(H)=0$ and $a\neq0$ with $\cC_a(f_b(t))=0$. Then $f_{ab}$ vanishes on $C$. So the hypothesis gives $\langle C\rangle=\cC^n$. A point $x\in C$ that is a zero of two independent linear forms has $\codim\langle x\rangle\geq2$ \ld{Lemma~3.1(e)}. As $\langle C\rangle=\cC^n$, the point $x$ is a component of $C\cap\langle x\rangle$, and $0>1+(n-2)-n$, so $\{x\}$ is atypical in $\cC^n$. The curve $C$ itself is not atypical in $\cC^n$, so $\{x\}$ is a maximal atypical subvariety, and Theorem~\ref{thm:main} with $Q=\cC^n$ leaves finitely many such points. By Remark~\ref{rem:classes}, all products that occur in this proof, in Sections~\ref{sec:reduction} to~\ref{sec:bdfin} and in Proposition~\ref{prop:omega}, have one isogeny class. So it does not use Lemma~\ref{lem:crossblock}, Zywina's Lemma~2.3 and Corollary~4.9, or the work of Tamagawa.
\end{proof}

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main}, Corollary~\ref{cor:bm} and Corollaries~\ref{cor:posall} and~\ref{cor:offan} have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-zilber-pink-curves}{GitHub} \cite{drinfeldzilberpinkcurves}. It is written for Lean version 4.36.0, Mathlib commit \texttt{fc4f59e} and version 4.36.0 of the Tau Ceti library, and it consists of about 110 files. It builds on the formalization of \LD{} \cite{drinfeldzilberpinklowdim}, which contains the parts of the formalizations of \cite{todorov-2026-weak-zilber-pink} and \cite{todorov-2026-unified-schanuel} that we use, and which the repository uses as a dependency at a fixed version. It contains no unproved statements, and all four results depend only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. The formal proofs follow the arguments of Sections~\ref{sec:reduction} to~\ref{sec:proof}.

\subsection{External hypotheses}

The results used in the proofs that are not available in Lean are stated as propositions and appear as hypotheses of the formal theorems. Each is stated in the form in which it is used, and this form was compared with its source. Theorem~\ref{thm:main} assumes the following.
\begin{itemize}
\item Pink's open image theorem \cite[Theorem~0.2]{pink-1997-mumford-tate} and the Tate conjecture for Drinfeld modules \cite{taguchi-1995-tate,taguchi-1996-phi-modules,tamagawa-1994-tate}, which enter through the results of \cite{todorov-2026-weak-zilber-pink}, in the same form as in the formalizations of \cite{todorov-2026-weak-zilber-pink}, \cite{todorov-2026-unified-schanuel} and \LD.
\item The open image theorem of Pink and R\"utsche \cite[Theorem~0.2]{pink-rutsche-2009-adelic-openness}, the lower bound of Bosser and Galateau \cite[Theorem~1.8]{bosser-galateau-2019-lower-bounds} and the counting theorem of Binyamini and Kato in the form \ld{Theorem~7.1}, in the same form as in the formalization of \LD{}, used in Proposition~\ref{prop:bh}. The derivation of \ld{Theorem~7.1} from \cite{binyamini-kato-2025-rigid-pila-wilkie} is not formalized.
\item Zywina's open image theorem at infinity \cite[Theorems~1.1 and~1.2 with Lemma~2.2(iii)-(v)]{zywina-2016-sato-tate-drinfeld}, as in the formalization of \LD{}, and the statement of \cite[Lemma~2.2(ii)]{zywina-2016-sato-tate-drinfeld} on the centre of $\fD_\lambda$, used in Section~\ref{sec:indep}.
\item Cutkosky's inequality \cite[Proposition~5.4]{cutkosky-2015-teissier} in the form \ld{Lemma~5.5}, for the surfaces $C'\times C'$ and functions of $v'-v$, used in Proposition~\ref{prop:rigid}.
\item For products with several isogeny classes only, Zywina's statement on the reduced norms of Frobenius elements \cite[Lemma~2.3]{zywina-2016-sato-tate-drinfeld}, as in the formalization of \LD{}, and the consequence \eqref{eq:zywina49} of \cite[Corollary~4.9]{zywina-2016-sato-tate-drinfeld}, used in Lemma~\ref{lem:crossblock}.
\end{itemize}
Corollary~\ref{cor:bm} assumes the same results except the last item. Corollary~\ref{cor:posall} assumes only the first item, and Corollary~\ref{cor:offan} assumes in addition Cutkosky's inequality in the form of \LD{} and, for part~(b), the results of the second item.

\subsection{The formal statements}

In the formalization, $\Fq$ is an arbitrary finite field, $k$ is the field of rational functions over it, and $\kb$ is any algebraically closed algebraic extension of $k$. The field $\Omega$ ranges over the algebraically closed fields containing $\kb$ in one universe. Varieties are represented by their sets of $\Omega$-points, cut out by ideals of polynomials, and special subvarieties are those of the formalization of \LD{}. In Corollary~\ref{cor:bm} the field $\Omega$ is an algebraically closed field containing $\kb$, which is no restriction, since every algebraically closed field containing $k$ contains a copy of $\kb$ and the linear forms are defined over $k$.

\subsection{Checking the statements}

The repository contains a file \texttt{CurvesChallenge.lean} that states Theorem~\ref{thm:main} and Corollary~\ref{cor:bm}, together with every definition they use and the external hypotheses, while their proofs and the proofs of the auxiliary lemmas that the definitions need are omitted. It imports only Mathlib and modules of the Tau Ceti library. The tool \texttt{lake comparator} checks that the formal development proves exactly these statements, with the same definitions. The formal statements are \texttt{ZilberPinkCurves.main} and \texttt{ZilberPinkCurves.cor\_bm}, and Corollaries~\ref{cor:posall} and~\ref{cor:offan} are \texttt{ZilberPinkCurves.posall}, \texttt{ZilberPinkCurves.offan\_a} and \texttt{ZilberPinkCurves.offan\_b}. The latter three are not stated in \texttt{CurvesChallenge.lean}, so the comparison does not cover them. The formalization is registered in the Palomar registry as entry \href{https://palomar-registry.org/entry?id=PALOMAR-2027-01-02-000202&version=1}{\texttt{PALOMAR-2027-01-02-000202}}, where this comparison is run independently. In Corollary~\ref{cor:posall} the formal statement takes $s\geq0$, since for negative $s$ the property $\mathrm{Pos}(X,s)$ is the case $s=0$.

\section*{Declarations}
Generative AI tools were used throughout the development of this work. The mathematical arguments were developed by the author with the assistance of ChatGPT (Astra~6.2 and~6.3, Sol~6.2 and~6.3) and Claude Opus~5.5, and the formalization in Lean~4 was carried out by AI agents using Claude Opus~5.5.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed on multiple occasions using Claude Opus~5.5. The formal proofs were checked by the Lean kernel, and the formal statements were checked with the Comparator tool.

The manuscript was prepared by the author with the assistance of Claude Opus~5.5.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}